\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\hypersetup{pdftitle={Unitary divisibility commutators: Rational similarity and nilpotency thresholds},pdfauthor={Muhamad Wakid}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\calA}{\mathcal A}
\newcommand{\ord}{\nu}

\newcommand{\ini}{\operatorname{init}}
\newcommand{\per}{\operatorname{per}}
\allowdisplaybreaks[2]
\title{Unitary divisibility commutators\\[3pt]\large Rational similarity and nilpotency thresholds}
\author{Muhamad Wakid\,\orcidlink{0009-0008-6274-778X}}
\date{}
\begin{document}
\lefthyphenmin=3\relax\righthyphenmin=3\relax
\maketitle
\begin{abstract}
Let $W$ and $D$ be the zeta matrices of unitary and ordinary divisibility
on $\{1,\ldots,N\}$. For $A=WD-DW$ and $B=WDW^{-1}D^{-1}-I$ we prove
$\operatorname{rank}(A^r)\ge\operatorname{rank}(B^r)$ over every field
and classify the truncations for which the two matrices are similar.
In characteristic zero or at least five, similarity holds exactly for
$N<5400$ or $11025\le N<37800$. In characteristics two and three the
respective ranges are $N<72$ and $N<3600$. For fixed $r\ge2$ the rational
rank difference is asymptotic to $c_rN$ with $c_r>0$.

In characteristic $p$ let $m_p(r)$ be the least $N$ with $A^r\ne0$.
We express it as a finite minimum over nonzero Pascal permanents with
repeated columns allowed. The normalized logarithm $\log m_p(r)/(r^2\log r)$
follows a continuous function $\Phi_p(\log_p r)$ of period one, with
minimum $1/(2(p-1))$. For every odd prime $p$ the maximum satisfies
$1/p<\beta_p=\Phi_p(0)<5/(4p)$ and occurs precisely at integer phases.
The decrease on both sides is of linear order, so $\Phi_p$ is not
differentiable there. The proof combines a reflection identity, an
exact formula for the least column-index sum through order $p(p-1)$,
and a differential operator that controls the cost of adding rows
at powers of $p$.
\end{abstract}
\noindent{\small\textit{2020 MSC.}
Primary 15A20, 11A25. Secondary 15A15, 11B65.\par}
\noindent{\small\textit{Keywords.}
Unitary convolution, divisibility matrix, Jordan form, nilpotency index, Pascal permanent, periodic fluctuations.\par}

\section{Introduction}\label{sec:1}

On $[N]=\{1,\ldots,N\}$ write $a\mid^*c$ when $a\mid c$ and $\gcd(a,c/a)=1$. Let
$W_{ac}=\mathbf 1_{a\mid^* c}$ and $D_{ac}=\mathbf 1_{a\mid c}$. We study
\begin{equation}\label{eq:1}
A=WD-DW,\qquad B=WDW^{-1}D^{-1}-I.
\end{equation}
Both matrices in \eqref{eq:1} are strictly upper triangular. Their ranks agree since
$A=B(DW)$. Over $\mathbb Q$ their nilpotency indices also agree~\cite[Cor. 6.2]{Wakid}.
These two equalities leave the ranks of the intermediate powers
undetermined. Those ranks decide whether the Jordan forms agree.
Problem~7.1 of~\cite{Wakid} asks for the precise set of truncations
giving rational similarity. Problem~7.2 asks how far one must truncate
to obtain a nonzero additive power in odd characteristic and whether
its normalized logarithm converges. We answer both questions.

\begin{theorem}[Power ranks and similarity]\label{res:1.1}
For every field $K$ and every $r\ge1$,
\begin{equation}\label{eq:2}
\operatorname{rank}_K(A^r)\ge\operatorname{rank}_K(B^r).
\end{equation}
If $\operatorname{char}K=0$ or $\operatorname{char}K\ge5$, then $A$ and $B$
are similar over $K$ exactly when
\begin{equation}\label{eq:3}
1\le N<5400\qquad\text{or}\qquad 11025\le N<37800.
\end{equation}
In these characteristics \eqref{eq:2} is strict at $r=2$ for every
other $N$. In characteristic two the similarity range is $1\le N<72$,
and in characteristic three it is $1\le N<3600$.
For each fixed $r\ge2$ there exists $c_r>0$ such that, as $N\to\infty$,
\begin{equation}\label{eq:4}
\operatorname{rank}_{\mathbb Q}(A^r)-\operatorname{rank}_{\mathbb Q}(B^r)=c_rN+o(N).
\end{equation}
\end{theorem}
Over $\mathbb Q$ the first gap occurs at $5400=2^3\cdot3^3\cdot5^2$. It closes at
$11025=(3\cdot5\cdot7)^2$ and reappears at $37800=7\cdot5400$. The argument giving
\eqref{eq:4} explains why a gap persists for every fixed higher power once $N$ is
sufficiently large.

\subsection{Least endpoints in prime characteristic}\label{sec:1.1}

For a prime $p$, let $m_p(r)$ be the least $N$ for which $A^r\ne0$ over $\mathbb F_p$,
with $m_p(0)=1$. A product entry ending at column $c$ uses only divisors of $c$.
Consequently this agrees with the least nonzero column defined in~\cite[Sec. 6]{Wakid}.
Let $p_s$ be the $s$th prime. Unmarked logarithms are natural. Put
\begin{equation}\label{eq:5}
L_p(r)=\prod_{s=1}^r p_s^{\,2+\lfloor(r-s)/(p-1)\rfloor},\qquad f_p(r)=\frac{\log m_p(r)}{r^2\log r}\quad(r\ge2).
\end{equation}
\begin{theorem}[Truncation thresholds]\label{res:1.2}
For $r\ge1$, formula \eqref{eq:17} computes $m_p(r)$ using at most
$\min\{p^r,\binom{2r-1}{r}\}$ multiplicity vectors. For integers $t\ge0$ and
$1\le a\le p-1$,
\begin{equation}\label{eq:6}
 m_p(a(p-1)p^t)=L_p(a(p-1)p^t).
\end{equation}
There is a continuous function $\Phi_p$ of period one with
$\min\Phi_p=1/(2(p-1))$ such that, for fixed $p$ as $r\to\infty$,
\begin{equation}\label{eq:7}
 f_p(r)=\Phi_p(\log_p r)
 \left(1+\frac{\log\log r}{\log r}\right)
 +O_p\!\left(\frac1{\log r}\right).
\end{equation}
Write $\beta_p=\max\Phi_p$. For odd $p$,
\begin{equation}\label{eq:8}
 \max\left\{\frac1p+\epsilon_p,\lambda_p\right\}
 \le\Phi_p(0)=\beta_p\le
 \frac{5p^3-3p^2+7p-7}{4p^4}<\frac5{4p},
\end{equation}
where $\epsilon_p>0$ and $\lambda_p$ are given in \eqref{eq:32} and
\eqref{eq:lambdap}. For every prime, the rational numbers $B_k$ in
\eqref{eq:24} satisfy $0\le\beta_p-B_k\le 1/(2p^k)$.
\end{theorem}

For $p=2$ the function is constant, since $m_2(r)=L_2(r)$ for all $r$.
For every odd prime the limit in Problem~7.2 of~\cite{Wakid} does
not exist. Along $r=(p-1)p^t$ the limit is $1/(2(p-1))$, whereas
along $r=p^t$ it is $\Phi_p(0)>1/p$. As $p$ runs through the odd primes,
\[
 \frac{23}{20}\le\liminf_{p\to\infty}p\beta_p
 \le\limsup_{p\to\infty}p\beta_p\le\frac54.
\]

\begin{theorem}[Location of the maximum]\label{th:main}
For every odd prime $p$,
\begin{equation}\label{eq:peak}
 \Phi_p(t)=\beta_p\quad\Longleftrightarrow\quad t\in\Z.
\end{equation}
The difference $\beta_p-\Phi_p(t)$ is of order $|t|$ as $t\to0$.
In particular $\Phi_p$ is not differentiable at any integer.
For every sequence of integers $r_j\to\infty$,
$f_p(r_j)\to\beta_p$ if and only if
$\operatorname{dist}(\log_p r_j,\Z)\to0$.
In particular $\lim_{k\to\infty}f_p(p^k)=\beta_p$.
\end{theorem}

The main quantity in Section~\ref{sec:8} is $J(n)$, the smallest sum
of column indices in a nonzero Pascal permanent of order $n$ modulo $p$.
Columns may repeat. Put $R(y)=\Phi_p(\log_p y)$ and $Q=p-1$.
We work on the full multiplicative period $[Q/p,Q]$.
A reflection identity and Theorem~\ref{th:norm} give an explicit
bound on $[2Q/p,Q]$. Affine permutations of the rows control $R$
on $[Q/p,1)$. To treat $(1,2Q/p]$ we prove that for $N=p^t=pM$,
\[
 J(N+j)\le J(N)+(M-1)j+J(j)\qquad(0\le j\le(p-2)M).
\]
The proof uses differential operators that remove additional rows
one at a time. Their weighted sum recovers a permanent of order $j$.
Passing to the limit gives a strict inequality throughout the
remaining interval.

\subsection{Relation to earlier work}\label{sec:1.2}

Cohen~\cite[Eq. (1.1)]{Cohen} studied unitary convolution by summing over complementary
coprime divisors. Snellman described the corresponding ring by generalized power
series~\cite{SnellmanA} and its truncation to $[N]$ by a monomial
quotient~\cite{SnellmanN}. In the truncated algebra, two positive powers of the same
prime have product zero. This relation permits the change of basis in
Lemma~\ref{res:2.1}.

Robinson and Barrett~\cite{RB} determined the Jordan blocks at
eigenvalue one of a Redheffer matrix. Sin and Thompson~\cite[Sec. 4]{ST}
constructed a Jordan form of the infinite divisor matrix. Here the
comparison involves two nilpotent commutators of finite divisibility matrices.
Bordell\`es~\cite[p. 5]{Bordelles} counted ordered factorizations into
pairwise coprime factors greater than one for a unitary analogue of
Redheffer's matrix. The same counts occur in $(B^r)_{ac}$ for
$a\mid^*c$ with $c/a>1$ powerful~\cite[Thm. 6.1]{Wakid}.
For the additive commutator, \cite[Thm. 6.4]{Wakid} gives
$L_p(r)\le m_p(r)\le(p_1\cdots p_r)^{r+1}$ and equality with the
lower bound for $p=2$.

We use a common basis for the conjugates $(DW)^iB(DW)^{-i}$.
In characteristic zero a change of variables isolates the first
positive-weight term that detects the rank gap. In prime characteristic
the same basis gives a sum over surjections, which reduces to a
minimum over square permanents. Grouping rows by residue yields the
scaling inequality for $\Phi_p$. For odd $p$, translation of row
indices in a truncated polynomial algebra determines $J$ at both
neighbours of every positive power of $p$.

\section{A multiplication formula}\label{sec:2}

Let $\mathcal U_N$ be the $K$-vector space with basis $[a]$ for $1\le a\le N$, and unit
$[1]$. Set
\[
[a][b]=\begin{cases}
{[ab]}&\gcd(a,b)=1\ \text{and }ab\le N,\\
0&\text{otherwise}.
\end{cases}
\]
This multiplication is associative. A product survives exactly when the factors are
pairwise coprime and their product is at most $N$. Write $x_{q,e}=[q^e]$ for a prime
$q$ and $e\ge1$, setting symbols beyond $N$ equal to zero. In particular
$x_{q,e}x_{q,f}=0$.

\subsection{Simultaneous coordinates for the conjugates}\label{sec:2.1}

Use row vectors, put $T=DW$, and denote multiplication by $g$ by $M_g$. All prime
products in this section run over $q\le N$.

\begin{lemma}[Multiplication formula]\label{res:2.1}
In a common basis independent of $i$ and $r$, the matrices $A^rT^{-r}$ and $B^r$ act
respectively as $M_{F_r}$ and $M_{F_1^r}$, where
\begin{equation}\label{eq:9}
v_{q,i}=\sum_{j=0}^i\binom ij x_{q,j+2},\qquad F_r=\prod_{i=0}^{r-1}\left(\prod_q(1+v_{q,i})-1\right).
\end{equation}
In particular $A^r=0$ if and only if $F_r=0$.
\end{lemma}

\begin{proof}
We first work on the divisors of $\prod_{q\le N}q^{\lfloor\log_q N\rfloor}$. Here each
order matrix is a tensor product over the primes. The subspace spanned by integers
greater than $N$ is invariant under these matrices, their inverses and the basis
changes below, since they only increase exponents. The quotient gives exactly the
truncation to $[N]$.

At one prime with exponents $0,\ldots,e$, let $Z$ be the upper triangular matrix of
ones and $H=\sum_{j=1}^e E_{0j}$, with $E_{ij}$ the matrix units. The local factors of
$D,W$ are $Z,I+H$. Since $H^2=0$,
\[
(I+H)Z(I-H)Z^{-1}=I+\sum_{j=2}^e E_{0j}.
\]
Indeed $(I+H)Z(I-H)-Z$ has just row zero possibly nonzero, with entries $\max(j-1,0)$.
Right multiplication by $Z^{-1}$ takes first differences.

In a local generating series let $z^j$ record the basis vector at exponent $j$. This
ordinary variable records labels only. Modulo $z^{e+1}$ the local factor
$Z(I+H)$ of $T$ sends $1$ to $1+2z/(1-z)$ and multiplies positive series
by $(1-z)^{-1}$. Thus $1\cdot T^i$ locally has constant coefficient one.
The excess over the identity in the preceding display kills its positive
part and sends $1$ to $z^2/(1-z)$. After right multiplication by
$T^{-i}$ the resulting series is
\[
\frac{z^2}{1-z}(1-z)^i=\sum_{j=0}^i\binom ij\frac{(-1)^jz^{j+2}}{1-z}.
\]
Take the series $(-1)^jz^{j+2}/(1-z)$ as the new basis vectors at labels $j+2\le e$,
retaining the existing vectors at labels zero and one when present. This triangular
change has diagonal entries $\pm1$. It preserves multiplication because products of two
positive local vectors vanish. In these coordinates $T^iBT^{-i}$ is multiplication by
$\prod_q(1+v_{q,i})-1$. Now use
\[
A^rT^{-r}=(BT)^rT^{-r}=\prod_{i=0}^{r-1}T^iBT^{-i}.
\]
The assertion about vanishing follows by evaluating multiplication at $[1]$.
\end{proof}

\subsection{Rank comparison over an arbitrary field}\label{sec:2.2}

Give $x_{q,e}$ weight $\max(e-2,0)$ and extend weights additively to surviving
monomials. The component of weight zero in $F_r$ is precisely $F_1^r$. For each weight
choose homogeneous inputs whose images under $M_{F_1^r}$ form a basis of its image in
that weight. Their images under $M_{F_r}$ remain independent. In any proposed relation,
the least weight of inputs with a nonzero coefficient gives a relation among the chosen
basis images. Since $T$ is invertible, $A^r$ and $A^rT^{-r}$ have equal
rank. Lemma~\ref{res:2.1} now gives \eqref{eq:2}.

The argument works in small characteristic because it uses only the weight-zero
component. For the general theory of Jordan types of multiplication maps in Artinian
algebras, see Iarrobino, Macias Marques and McDaniel~\cite[Sec. 2A]{IMM}. Here the
multiplier representing $A^rT^{-r}$ depends on $r$, whereas the multiplier for $B^r$ is
a power of one element.

\section{Rank gaps and rational similarity}\label{sec:3}

Work over $\mathbb Q$. Put $L_i=\sum_q v_{q,i}$. Since $v_{q,i}^2=0$, the $i$th factor
of $F_r$ in \eqref{eq:9} is $\exp(L_i)-1$, which is $L_i$ times a unit. These series
terminate by nilpotence. Thus the ranks of $A^r$ and $B^r$ equal the ranks of
multiplication by $\prod_{i<r}L_i$ and $L_0^r$, respectively.

\subsection{Centering the linear factors}\label{sec:3.1}

Fix $r\ge2$. Put $X_e=\sum_q x_{q,e}$, $U=X_2$, $V=X_3$. Then $L_0=U$ and
$L_i=\sum_{j=0}^i\binom ij X_{j+2}$. Apply the following automorphism to
$\prod_{i<r}L_i$ alone, fixing the generators $x_{q,e}$ for $e\ne2$.
\begin{equation}\label{eq:10}
x_{q,2}\longmapsto x_{q,2}-\sum_{j=1}^{r-1}d_j x_{q,j+2},\qquad d_j=\frac1r\sum_{i=0}^{r-1}\binom ij.
\end{equation}
The substitution preserves repeated-prime zero products and respects the truncation
because it only increases exponents in the added terms. Reversing the signs gives its
inverse.

The transformed factors are $U+Y_i$ with $\sum_iY_i=0$. Use the weights of
Section~\ref{sec:2.2}. The weight-one part of $Y_i$ is $(i-(r-1)/2)V$. Thus the
transformed product is
\begin{equation}\label{eq:11}
C_r=U^r-\frac{r(r^2-1)}{24}U^{r-2}V^2+\text{terms of weight at least three}.
\end{equation}
Indeed the linear sum vanishes, and the quadratic sum is $-\tfrac12\sum_i Y_i^2$ times
$U^{r-2}$. The sum of the squared deviations of $0,\ldots,r-1$ from their mean is
$r(r^2-1)/12$.

\subsection{Independent images}\label{sec:3.2}

Let $P_j=\prod_{s=1}^j p_s$. For a fixed $r\ge2$ put
\begin{equation}\label{eq:12}
P=P_{r+1},\qquad T_r=6P^2,\qquad H=(P_{r+2}/2)^2.
\end{equation}
Since $p_{r+2}\ge7$, we have $H>T_r$. Call a squarefree integer $b$ admissible if
$\gcd(b,P)=1$, $bT_r\le N$, and every set of $r+1$ distinct primes coprime to $b$ whose
squared product is at most $N/b$ contains $2$. In particular every squarefree $b$
coprime to $P$ in $(N/H,N/T_r]$ is admissible, since $H$ is the smallest product of
$r+1$ distinct prime squares avoiding $2$. For every admissible $b$ put
\begin{equation}\label{eq:13}
w_b=[b]\sum_{q\nmid b}\alpha_q x_{q,2},\qquad \alpha_2=-r,\quad\alpha_q=1\quad(q\ne2).
\end{equation}
For every surviving term in $U^rw_b$, the $r+1$ primes occurring as squares include
$2$. Its coefficient is $r!$ times the sum of the corresponding $\alpha_q$ in
\eqref{eq:13}, hence zero.

On the other hand, $[bT_r]$ survives. Its two cubes occur at $2,3$ and its $r-1$
squares at the other primes of $P$. Its coefficient in $U^{r-2}V^2w_b$ is
$2(r-2)!(r-1)$. The input square can be any of those $r-1$ squares. By \eqref{eq:11}
the first nonzero part of $C_rw_b$ has weight two. Every term in that part has exactly
$r-1$ primes of exponent two.

For each weight choose homogeneous inputs whose $U^r$-images form a basis of the image
in that weight. Their $C_r$-images have precisely those leading components. In
particular, each such component is supported on terms having at least $r$ primes of
exponent two. The weight-two parts just constructed have disjoint support from these,
and from one another since the primes of exponent one recover $b$. Taking the lowest
weight of any purported relation proves independence of the combined family.

It follows that the rank difference in \eqref{eq:4} is at least the number of
admissible $b$.

\subsection{The intervals of strict inequality}\label{sec:3.3}

Take $r=2$. Here \eqref{eq:10} sends $U$ to $U-V/2$, so $C_2=U^2-V^2/4$ exactly. We
write $C=C_2$. The parameters in \eqref{eq:12} are $T_2=5400$ and $H=11025$.

For $b=1$ the construction in Section~\ref{sec:3.2} applies for $5400\le N<11025$,
since the least triple avoiding $2$ gives $(3\cdot5\cdot7)^2=11025$. For $b=7$ it
applies for $37800\le N<7(3\cdot5\cdot11)^2$. If $N\ge59400$, put $n=\lfloor
N/5400\rfloor\ge11$. There exists a prime $b\ge11$ with $n/2<b\le n$. Take $11$ if
$11\le n\le19$ and use Bertrand's postulate~\cite{Erdos} at $\lceil n/2\rceil$
otherwise. Then
\[
5400b\le N<5400(n+1)\le10800b<11025b.
\]
The intervals overlap and cover every $N\ge37800$.

\subsection{Equality of the remaining ranks}\label{sec:3.4}

Assume \eqref{eq:3}. We prove $\ker M_{U^2}\subseteq\ker M_{V^2}$. This gives $\ker
M_{U^2}\subseteq\ker M_C$, so the rank comparison forces equality.

Group inputs by the integer $b$ formed from all their prime powers of exponent
different from two, and by the number $s$ of exponents equal to two. Here $b$ need not
be squarefree. Multiplication by $U^2$ preserves $b$ and raises $s$ by two, so its
kernel splits over these groups.

\smallskip\noindent\emph{Case $s=0$.}
The input space for each $b$ is one-dimensional. A surviving pair of cubes gives a
surviving pair of squares on the same primes.

\smallskip\noindent\emph{Case $s\ge2$.}
Any nonzero product with $V^2$ would be at least $(2\cdot3\cdot5\cdot7)^2=44100$.

\smallskip\noindent\emph{Case $s=1$.}
One square and two cubes cost at least $5400b$. Thus $b\ge7$ is impossible.
The value $4$ is excluded because its prime has exponent exactly two.
For $b\in\{2,3,5,6\}$, at least one prime $q\in\{2,3,5\}$ divides $b$.
The square and the two cubes must avoid $q$. For $q=2,3,5$,
respectively, this gives the lower bounds
\[
2\cdot3^3\cdot 5^3\cdot 7^2=330750,\quad 3\cdot2^3\cdot 5^3\cdot 7^2=147000,\quad 5\cdot2^3\cdot 3^3\cdot 7^2=52920.
\]
Only $b=1$ and $N\ge11025$ remain in this case. For an input $\sum_q a_q x_{q,2}$ in
the kernel, $a_i+a_j+a_k=0$ on every admissible square triple. All four triples on
$2,3,5,7$ occur. Subtraction makes these four coefficients equal, hence zero. Every
larger prime in an admissible triple also occurs with $2,3$, forcing its coefficient to
vanish. Lowering the two cube exponents to two now proves the kernel inclusion.

The first ranks agree. For the third powers only squarefree inputs can contribute, as
four squared primes would cost at least $44100$. Different such inputs have disjoint
outputs, distinguished by the primes of exponent one. For both $L_0L_1L_2$ and $U^3$ an
input contributes exactly when three new squares fit, with coefficient $6$ on each such
triple of squares. Any term with a higher exponent requires the same
three squares to fit, by lowering the exponents to two.
All higher powers vanish. For a nilpotent matrix $X$, the difference
$\operatorname{rank}(X^{r-1})-\operatorname{rank}(X^r)$ counts the blocks of size at
least $r$. Thus the power ranks determine the Jordan partition, proving \eqref{eq:3}.

\section{Limiting ranks}\label{sec:4}

We now count the independent images constructed in Section~\ref{sec:3.2}. The existence
of both limits follows by grouping the basis elements according to their primes of
exponent one.

\begin{proposition}[Limiting ranks]\label{res:4.1}
For every field $K$ and fixed $r\ge1$, both $\operatorname{rank}_K(A^r)/N$ and
$\operatorname{rank}_K(B^r)/N$ have limits. For $r\ge2$ their difference $c_r$ over
$\mathbb Q$ satisfies, with the notation of \eqref{eq:12},
\begin{equation}\label{eq:14}
c_r\ge\left(\frac1{T_r}-\frac1H\right)\frac{\varphi(P)}P\prod_{q\nmid P}(1-q^{-2})>0.
\end{equation}
\end{proposition}
\begin{proof}
Call $m$ powerful if every prime dividing it has exponent at least two, allowing $m=1$.
For the counting problem for powerful numbers, see Golomb~\cite{Golomb}. Each integer
has a unique expression $bm$ where $b$ is squarefree, $m$ is powerful and
$\gcd(b,m)=1$. The primes of $b$ are exactly those occurring to exponent one. Both
multipliers of Lemma~\ref{res:2.1} preserve this part.

Fix either multiplier. At a fixed $b$, the space has basis $[bm]$ with $m$ powerful,
coprime to $b$ and at most $t=\lfloor N/b\rfloor$. The rank on this subspace depends
only on $t$ and on which primes up to $\sqrt t$ divide $b$. Indeed those are the only
primes that can occur in $m$ or be adjoined. Let $Q_t=\prod_{q\le\sqrt t}q$ and write
the block rank as $R(t,\gcd(b,Q_t))$. It is independent of $N$ once these data are
specified.

For fixed $t$ and $d\mid Q_t$, the squarefree $b$ with $\gcd(b,Q_t)=d$ have density
\begin{equation}\label{eq:15}
\delta_t(d)=\frac1d\,\frac{\varphi(Q_t)}{Q_t}\prod_{q\nmid Q_t}(1-q^{-2}).
\end{equation}
Indeed $b=du$ with $u$ squarefree and coprime to $Q_t$. Imposing the square
restrictions only at primes $q\le y$ gives the finite product by the Chinese remainder
theorem, and the omitted upper density is at most $\sum_{q>y}q^{-2}$. Applying
\eqref{eq:15} on the intervals $N/(t+1)<b\le N/t$ gives the candidate limit
\[
\sum_{t\ge1}\frac{1}{t(t+1)}\sum_{d\mid Q_t}\delta_t(d)R(t,d).
\]
To justify passage to the limit, note that each powerful number is $u^2v^3$ with $v$
squarefree, by separating the odd exponents. Thus there are at most $\sqrt
x\sum_{v\ge1}v^{-3/2}$ powerful numbers up to $x$. The contribution before
normalization from $t>T$ is bounded by
\[
O\left(\sum_{b\le N/T}\sqrt{N/b}\right)=O(N/\sqrt T).
\]
This uniform tail bound proves convergence to the displayed series. The density
calculation \eqref{eq:15} also applies to any fixed squarefree modulus $P$ in place of
$Q_t$. Thus the squarefree integers coprime to $P$ in $(N/H,N/T_r]$ have count equal to
$N$ times the explicit lower bound in \eqref{eq:14}, up to $o(N)$. Each is admissible.
This proves \eqref{eq:14} and the asymptotic assertion of Theorem~\ref{res:1.1}.
\end{proof}

\section{An exact formula for the first nonzero truncation}\label{sec:5}

Fix a prime $p$ and work over $\mathbb F_p$. For $r\ge1$ and $a=(a_0,\ldots,a_{r-1})$
with nonnegative integer entries, list $a_j$ copies of $j+2$ in decreasing order as
$e_1,\ldots,e_d$. Set
\[
M(a)=\prod_{s=1}^d p_s^{e_s},\qquad I_r=\{0,\ldots,r-1\},
\]
\begin{equation}\label{eq:16}
H_r(a)=\sum_{S\subseteq I_r}(-1)^{r-|S|}\prod_{j=0}^{r-1}\left(\sum_{i\in S}\binom ij\right)^{a_j}\quad\text{in }\mathbb F_p,
\end{equation}
using $0^0=1$.

\begin{proposition}[Finite minimization]\label{res:5.1}
The least endpoint satisfies
\begin{equation}\label{eq:17}
 m_p(r)=\min\left\{M(a):a\in\{0,\ldots,p-1\}^r,\
 \sum_{j=0}^{r-1}a_j=r,\ H_r(a)\ne0\right\}.
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{res:2.1} the least truncation is the smallest integer whose basis vector
has a nonzero coefficient in $F_r$. All positive exponents there lie between $2$ and
$r+1$. For a prescribed monomial, distinguish its $d$ primes and put $j_\ell=e_\ell-2$.
Its coefficient is
\begin{equation}\label{eq:18}
\sum_{\sigma:\{1,\ldots,d\}\twoheadrightarrow I_r}\ \prod_{\ell=1}^d \binom{\sigma(\ell)}{j_\ell}.
\end{equation}
Each factor in \eqref{eq:9} chooses a nonempty set of primes, and different factors
must choose disjoint sets. Inclusion-exclusion on the unused rows turns \eqref{eq:18}
into \eqref{eq:16}. For $d=r$ this is Ryser's formula~\cite[p. 27]{Ryser} applied to
the transpose of the matrix with columns $(\binom{i}{j_\ell})_{i\in I_r}$. For $d>r$
the sum still counts weighted surjections, with several primes allowed in the same row.

Suppose the coefficient is nonzero. Group the surjections by their
partitions into $r$ nonempty fibres. For some partition the permanent
whose column for each block $C$ is
$i\mapsto\prod_{\ell\in C}\binom{i}{j_\ell}$ is nonzero. Each such
column is an integral linear combination of $\binom ih$ with
$h\le\sum_{\ell\in C}j_\ell$. Indeed, classify tuples of subsets of an
$i$-element set of the given sizes by the size $h$ of their union.
Terms with $h\ge r$ vanish on $I_r$. Multilinearity therefore gives
indices $h_C\le\sum_{\ell\in C}j_\ell$ forming a nonzero permanent of
order $r$.

If the original primes are $q_\ell$, assign the column for $C$ to
$Q_C=\min_{\ell\in C}q_\ell$. These primes are distinct and
\[
 Q_C^{h_C+2}\le Q_C^{2+\sum_{\ell\in C}j_\ell}
 \le\prod_{\ell\in C}q_\ell^{j_\ell+2}.
\]
The last inequality is strict for a nonsingleton block. Thus every
minimizer has $d=r$. A permanent with $p$ identical columns vanishes
modulo $p$, since permuting those distinguished positions gives
orbits of size $p!$ with equal summands. This gives the multiplicity cap.
Pairwise interchange assigns the largest exponents to the smallest
primes. Taking each index once gives a triangular Pascal matrix with
permanent one. Hence the minimum is finite. Its candidate count is
$[x^r](1+x+\cdots+x^{p-1})^r$, bounded by both $p^r$ and the number
$\binom{2r-1}{r}$ of weak compositions of $r$ into $r$ parts.
\end{proof}

Every candidate in \eqref{eq:17} has $d=r$. The multiplicity restriction
implies $e_s\ge2+\lfloor(r-s)/(p-1)\rfloor$ for $1\le s\le r$. By
\eqref{eq:5}, $m_p(r)\ge L_p(r)$, with equality for $p=2$ by the triangular example.

We shall need the exact threshold in characteristic three. For $r=3$
the cap forces the largest exponent to be at least three. If the
second exponent is also at least three, the product is at least
$2^3 3^3 5^2>2^4 3^2 5^2$. Hence the only possible smaller list is
$(3,2,2)$, whose permanent is $2\sum_{i=0}^2 i=0$ in $\F_3$.
For $(4,2,2)$ it is $2\sum_{i=0}^2\binom i2=2$.
Thus $m_3(3)=2^4 3^2 5^2=3600$.

\begin{proposition}[Similarity in positive characteristic]\label{prop:fields}
The similarity assertions of Theorem~\ref{res:1.1} hold over every
field of positive characteristic.
\end{proposition}
\begin{proof}
Use the blocks of Proposition~\ref{res:4.1}, indexed by the product $b$
of the primes occurring to exponent one. The two multipliers
representing $A^rT^{-r}$ and $B^r$ preserve them. The rank comparison of
Section~\ref{sec:2.2} holds separately on each block.

Let $I$ be the ideal generated by all $x_{q,e}$ with $e\ge2$.
If $N/b<44100=(2\cdot3\cdot5\cdot7)^2$, then $I^4$ annihilates this
block. Write $D_i'=\prod_q(1+v_{q,i})-1$. In odd characteristic,
since repeated prime factors give zero,
\[
 D_i'\equiv L_i(1+L_i/2)\pmod{I^3}.
\]
Consequently $D_0'D_1'$ and $(D_0')^2$ act as $L_0L_1$ and $U^2$
times units, respectively. The triple products equal $L_0L_1L_2$
and $U^3$ on the block. Centering the two factors as in
Section~\ref{sec:3.3} preserves the block and gives $U^2-V^2/4$.

For $p\ge5$ and $N<37800$ all blocks satisfy this cutoff. The proof
in Section~\ref{sec:3.4} uses only the invertibility of $2$ and $3$
in the triple equations and the coefficients of square triples.
This proves similarity on \eqref{eq:3}. For the first gap take $b=1$.
For $37800\le N<59400$ take $b=7$, and for $N\ge59400$ take the prime
$b$ of Section~\ref{sec:3.3}. In each case $b$ is coprime to $30$ and
$5400\le N/b<11025$. The vector $w_b$ from \eqref{eq:13} is killed
by $U^2$, while its image under $U^2-V^2/4$ has coefficient $-1/2$
at $[5400b]$. Each term of this image has exactly one prime of
exponent two. The leading images for $U^2$ have at least two, so
Section~\ref{sec:3.2} gives a strict rank inequality on this block. Summing over the other blocks preserves strictness.

For $p=3$ we have $F_1^3=0$ by Frobenius, since every nonconstant
basis monomial squares to zero. Thus $B^3=0$, whereas $A^3\ne0$ for
$N\ge3600$ since $m_3(3)=3600$. Below $3600$ both cubes vanish.
For the second powers group the inputs as in Section~\ref{sec:3.4}.
With at least one square already present, adding two cubes costs
at least $5400$. With no square present, a surviving pair of cubes
implies a surviving pair of squares. Hence the same kernel inclusion
proves equality of the second ranks.

For $p=2$, Frobenius gives $B^2=0$ and
$m_2(2)=L_2(2)=72$. Below $72$ both squares vanish.
In all cases the first ranks agree, and power ranks determine the
similarity class of a nilpotent matrix over any field. In characteristic
zero the rational ranks are unchanged by extension of scalars.
\end{proof}

\section{A continuous profile for the thresholds}\label{sec:6}

We first separate the prime weights in \eqref{eq:17} from the cost
of the column indices. Grouping the rows by residue then relates
this latter cost at different scales.

\subsection{The minimum sum of column indices}\label{sec:6.1}

For any $d\ge1$ and list $\mathbf j=(j_1,\ldots,j_d)\in I_r^d$, put
$a_i(\mathbf j)=\#\{\ell:j_\ell=i\}$ and
$\widetilde H_r(\mathbf j)=H_r(a(\mathbf j))$.
Thus $\widetilde H_r$ is the sum in \eqref{eq:18}. Define
\begin{equation}\label{eq:19}
 J(r)=\min_{\widetilde H_r(\mathbf j)\ne0}\sum_{\ell=1}^d j_\ell,
 \qquad J(0)=0 .
\end{equation}

\begin{lemma}[Square reduction]\label{lem:square}
The minimum in \eqref{eq:19} is attained with $d=r$. Equivalently,
$J(r)$ is the least sum of the column indices in a nonzero permanent
of order $r$ with entries $\binom{i}{j_\ell}$, $i\in I_r$.
Column positions are distinguished even when indices coincide.
\end{lemma}
\begin{proof}
In the partition argument of Proposition~\ref{res:5.1} we have
$\sum_C h_C\le\sum_\ell j_\ell$. Conversely every such permanent of order
$r$ is a special case of \eqref{eq:18}.
\end{proof}

Both minima now use the same feasible square lists, though their
minimizers need not coincide. For fixed $p$, as $r\to\infty$,
\begin{equation}\label{eq:20}
 \log m_p(r)=J(r)(\log r+\log\log r)+O_p(r^2).
\end{equation}
Indeed, let $L=\log r+\log\log r$. By the prime number theorem
\cite[Eq. (27.12.1)]{DLMF}, $\log p_s=\log s+\log\log s+O(1)$ for
$s\ge3$. Since $\log(\log r/\log s)\le\log(r/s)$ for $3\le s\le r$
and $\sum_{s\le r}\log(r/s)=O(r)$, we have
$\sum_{s\le r}|\log p_s-L|=O(r)$, including the first two primes.
Every exponent is at most $r+1$, so the logarithmic cost of a candidate
is $(\sum_\ell j_\ell+2r)L+O(r^2)$ uniformly over the lists.
Minimizing gives \eqref{eq:20}. The triangular list gives
$J(r)\le\binom r2$, so in particular $f_p(r)=J(r)/r^2+o(1)$.

\subsection{Two-sided scaling}\label{sec:6.2}

For a power $q$ of $p$ write $r=nq+s$, $n\ge1$, $0\le s<q$, and put
$n_u=n+\mathbf1_{u<s}$ for $0\le u<q$ and
$\mathcal D=q((q-s)J(n)+sJ(n+1))$.

\begin{lemma}[Two-sided scaling]\label{res:6.1}
With this notation,
\begin{equation}\label{eq:21}
 \mathcal D+nJ(q)+J(s)\le J(r)
 \le\mathcal D+n\binom q2+\binom s2
 \le\mathcal D+\frac{r(q-1)}{2}.
\end{equation}
\end{lemma}
\begin{proof}
Write rows as $aq+u$ and column indices as $hq+v$, with $0\le u,v<q$.
Comparing coefficients in $(1+z)^{aq+u}=(1+z^q)^a(1+z)^u$ gives
\begin{equation}\label{eq:22}
 \binom{aq+u}{hq+v}\equiv\binom ah\binom uv\pmod p.
\end{equation}
Take a minimizing permanent from Lemma~\ref{lem:square}. Grouping rows by
$u$ and expanding the permanent over allocations of columns to the groups,
some allocation contributes a nonzero product of permanents. Within each
group the factors $\binom uv$ are column scalars, so its indices $h$
sum to at least $J(n_u)$. Grouping instead by $a$ makes the factors
$\binom ah$ column scalars. There are $n$ full groups and, if $s>0$,
one group of size $s$. The two allocations may differ, but both bounds
concern the same list. Thus
\begin{equation}\label{eq:23}
 q\sum_\ell h_\ell\ge\mathcal D,\qquad
 \sum_\ell v_\ell\ge nJ(q)+J(s).
\end{equation}
For the upper bound use an optimal square list for $n_u$ in each
group, lifting $h$ to $hq+u$. These indices are below $r$.
The resulting matrix is block lower triangular in residue order
with the chosen diagonal permanents. Its permanent is their nonzero
product. The additional cost is $\sum_u u n_u=n\binom q2+\binom s2$.
\end{proof}

\subsection{Interpolation on nested grids}\label{sec:6.3}

For each $k\ge0$ interpolate linearly between the following values on $[1,p]$ and
define $B_k$ by
\begin{equation}\label{eq:24}
G_k(n/p^k)=p^{-2k}J(n)\quad(p^k\le n\le p^{k+1}),\qquad B_k=\max_{1\le x\le p}\frac{G_k(x)}{x^2}.
\end{equation}
\begin{theorem}[Uniform convergence]\label{res:6.2}
The functions $G_k$ converge uniformly and monotonically to a continuous function $G$
with $G(p)=p^2G(1)$. The upper limit of $f_p$ is given by
\begin{equation}\label{eq:25}
\beta_p=\limsup_{r\to\infty} f_p(r)=\max_{1\le x\le p}\frac{G(x)}{x^2},\qquad 0\le\beta_p-B_k\le\frac{1}{2p^k}.
\end{equation}
\end{theorem}
\begin{proof}
Take $\ell>k$, $q=p^{\ell-k}$, and a fine grid point $x=r/p^\ell$. With $r=nq+s$ as
above, the interpolation in \eqref{eq:24} gives $G_k(x)=\mathcal D/p^{2\ell}$. Divide
\eqref{eq:21} by $p^{2\ell}$ to obtain
\begin{equation}\label{eq:26}
0\le G_\ell(x)-G_k(x)\le\frac{x}{2p^k}.
\end{equation}
Both functions are affine on each fine grid interval, so \eqref{eq:26} holds throughout
$[1,p]$. This proves monotonicity and uniform convergence. The endpoint relation
follows from $G_k(p)=p^2 G_{k+1}(1)$.

For $p^k\le r<p^{k+1}$ take $x_r=r/p^k$. Letting $\ell\to\infty$ in
\eqref{eq:26} gives
\[
 0\le\frac{G(x_r)}{x_r^2}-\frac{J(r)}{r^2}\le\frac1{2r}.
\]
Together with \eqref{eq:20} this gives
\begin{equation}\label{eq:27}
 f_p(r)=\frac{G(x_r)}{x_r^2}
 \left(1+\frac{\log\log r}{\log r}\right)+O_p(1/\log r).
\end{equation}
Every $x\in[1,p]$ is approached by such grid points along a sequence of increasing $r$.
The continuity of $G$ gives the maximum in \eqref{eq:25}. Letting $\ell$ tend to
infinity in \eqref{eq:26} and dividing by $x^2$ gives the error bound.

On each grid interval in \eqref{eq:24} we have $G_k(x)=a x+b$ with rational $a,b$. It
suffices to evaluate $G_k(x)/x^2$ at both endpoints and at the stationary point $-2b/a$
if $a\ne0$ and the point lies inside. This computes $B_k$ by finite rational arithmetic.
\end{proof}

Define $\Phi_p(t)=G(p^t)/p^{2t}$ for $0\le t\le1$ and extend with period one. The
endpoint relation makes this function continuous. By \eqref{eq:27} we obtain the
asymptotic formula in \eqref{eq:7}. In particular for each $1\le x\le p$,
\begin{equation}\label{eq:28}
\lim_{k\to\infty} f_p(\lfloor xp^k\rfloor)=G(x)/x^2.
\end{equation}
Equation \eqref{eq:25} gives a convergent series
$\beta_p=B_0+\sum_{k\ge0}(B_{k+1}-B_k)$ with nonnegative terms and remainder at most
$1/(2p^k)$ after reaching $B_k$.

\section{Bounds for the periodic function}\label{sec:7}

\subsection{Attaining the minimum}\label{sec:7.1}

Take $q=p^t$ and $r=(p-1)q$. By \eqref{eq:22} we have $\binom{u+bq}{j}\equiv\binom
uj\pmod p$ for $0\le u,j<q$ and $0\le b<p$. Use $p-1$ copies of every column index
$0\le j<q$ in Proposition~\ref{res:5.1}. Group the rows $u+bq$, $0\le b<p-1$, by $u$
and the columns by $j$. The matrix is block lower triangular with all-ones diagonal
blocks of size $p-1$. Every permutation contributing a nonzero term matches
each row block to its own column block, starting at block zero. The permanent is $((p-1)!)^q\ne0$. This proves \eqref{eq:6}
for $a=1$. The other values of $a$ follow from the equality criterion
after Theorem~\ref{th:norm}.

The prime number theorem gives $\log p_s\sim\log s$. Since the rounding and constant
terms contribute $O(\log(p_1\cdots p_r))$, we obtain
\begin{equation}\label{eq:29}
\log L_p(r)=\frac1{p-1}\sum_{s=1}^r(r-s)\log p_s+O(r\log r)\sim\frac{r^2\log r}{2(p-1)}.
\end{equation}
For the equivalence in \eqref{eq:29} restrict first to $s\ge\varepsilon r$, where $\log
p_s/\log r\to1$ uniformly, and then let $\varepsilon$ tend to zero. Combining
\eqref{eq:6}, \eqref{eq:29} and $m_p(r)\ge L_p(r)$ gives the minimum in \eqref{eq:7},
attained at $\log_p(p-1)$ by \eqref{eq:28}. When $p=2$ equality with $L_2(r)$ holds for
every $r$, so $\Phi_2$ is identically $1/2$.

\subsection{Digit sums at powers of the characteristic}\label{sec:7.2}

Take $r=p^t$, $t\ge1$, and any list with
$\widetilde H_r(\mathbf j)\ne0$. Let
$i_h,j_{\ell,h}$ denote base-$p$ digits, numbered from zero. Lucas'
congruence~\cite[Sec. 1]{Mestrovic} follows by iterating \eqref{eq:22}. It gives
\begin{equation}\label{eq:30}
\binom{i}{j_\ell}=\prod_{h=0}^{t-1}\binom{i_h}{j_{\ell,h}}\quad\text{in }\mathbb F_p.
\end{equation}
Fix $h$. Partition the $r$ rows into $r/p$ lines by holding all other digits fixed. On
each line independently translate digit $h$ by an element of $\mathbb F_p$. The product
of these translation groups acts freely on the surjections in \eqref{eq:18} by
postcomposition, since a row permutation fixing a surjection fixes every row.

Some orbit has nonzero total weight. For a representative $\sigma$, summing the weights
over its orbit amounts to summing over all translations, each once. By \eqref{eq:30}
the sum factors into a constant from the other digits and one factor per line $D$,
namely
\[
\sum_{u\in\mathbb F_p}\prod_{\ell:\,\sigma(\ell)\in D}\binom{\sigma(\ell)_h+u}{j_{\ell,h}}.
\]
The binomial in this sum is a polynomial in the upper argument since its lower digit is
less than $p$. A polynomial of degree below $p-1$ sums to zero over $\mathbb F_p$, by
summing the monomials over the cyclic group of nonzero elements and treating constants
separately.

Consequently every line in this orbit must receive digit sum at least $p-1$. The orbit
may depend on $h$, but the digit sums depend only on the list. This gives
the first bound below for every such list. Choosing a minimizing list for
the second assertion gives
\begin{equation}\label{eq:31}
S_h=\sum_\ell j_{\ell,h}\ge\frac{r(p-1)}p,\qquad J(r)=\sum_{h=0}^{t-1}p^hS_h\ge\frac{r(r-1)}p.
\end{equation}
\subsection{A strict improvement for odd primes}\label{sec:7.3}

Choose a minimizing square list. For large $t$ the leading digits
cannot all attain their bounds in \eqref{eq:31}. We
show that $\Phi_p(0)\ge 1/p+\epsilon_p$ for each odd prime, with
\begin{equation}\label{eq:32}
\epsilon_p=\begin{cases}4/3^8 & p=3,\\ 60/5^6 & p=5,\\ (p^2-8p+10)/p^4 & p\ge7.\end{cases}
\end{equation}
Fix $1\le k\le t$. For each possible prefix $z$ of $k$ leading digits let $s(z)$ denote
its digit sum. Each prefix has $r/p^k$ possible suffixes. By the multiplicity
restriction at most $(p-1)r/p^k$ columns have this prefix. Since there are at least $r$
columns, for any positive integer $m$ we obtain
\begin{equation}\label{eq:33}
\sum_{h=t-k}^{t-1}S_h\ge mr-\frac{(p-1)r}{p^k}\sum_z\max\{m-s(z),0\}.
\end{equation}
For $1\le m\le 2p$ the deficit has the exact expression
\[
 \sum_z\max\{m-s(z),0\}
 =[X^{m-1}]\frac{(1-X^p)^k}{(1-X)^{k+2}}
 =\binom{k+m}{k+1}-k\binom{k+m-p}{k+1},
\]
where the second term is zero for $m\le p$. Indeed the prefix
generating function is $(1+X+\cdots+X^{p-1})^k$ and the deficit
contributes the factor $(1-X)^{-2}$.
Take $(k,m)=(4,4)$ for $p=3$, $(3,4)$ for $p=5$ and $(2,3)$ for $p\ge7$.

In each case \eqref{eq:33} exceeds the sum of the $k$ lower bounds in \eqref{eq:31} by
at least $r p^k\epsilon_p$. Every individual excess is nonnegative and the smallest
place value among those digits is $r/p^k$. Thus
\begin{equation}\label{eq:34}
J(r)=\sum_{h=0}^{t-1}p^h S_h\ge\frac{r(r-1)}p+r^2\epsilon_p.
\end{equation}
Dividing \eqref{eq:34} by $r^2$ and using \eqref{eq:20} and \eqref{eq:28} with $x=1$
gives the claim. Since $p^2-8p+10>0$ for $p\ge7$, all three values in \eqref{eq:32} are
strictly positive.

\subsection{An explicit upper bound}\label{sec:7.4}

Fix an odd prime $p$. We construct $r$ columns whose Pascal matrix has nonzero
permanent modulo $p$. If their sum of indices is $S$, then $J(r)\le S$ by \eqref{eq:18}
and \eqref{eq:19}. By \eqref{eq:20} it suffices to bound $S/r^2$.

For $r\ge p$, let $q$ be the largest power of $p$ at most $r$. Write $r=aq+s$, $1\le
a\le p-1$, $0\le s<q$, and $x=s/q$. Group the rows $u+bq$ by residue $u$ modulo $q$.
The group size is $n_u=a+\mathbf 1_{u<s}$. In the corresponding column group take $n_u$
copies of $u$ when $n_u<p$. If $n_u=p$, use $p-1$ copies of $u$ and one of $u+(p-1)q$.

By \eqref{eq:22} the matrix, with groups ordered by residue, is block lower triangular.
Each diagonal block of size less than $p$ has permanent $n_u!$. In a full block the
exceptional column forces the row $b=p-1$, leaving permanent $(p-1)!$. The total
permanent is nonzero. Summing the indices gives
\begin{equation}\label{eq:35}
S=a\frac{q(q-1)}2+\frac{s(s-1)}2+\mathbf 1_{a=p-1}(p-1)qs.
\end{equation}
This construction also works for $r=pq$ using $p$ rows per group. In particular, at a
power $q\ge p$ it gives, by using group modulus $q/p$,
\begin{equation}\label{eq:36}
S\le\left(\frac12-\theta_p\right)q^2,\qquad \theta_p=\frac{(p-1)(p-2)}{2p^2}.
\end{equation}
Indeed the index sum there is $p(q/p)(q/p-1)/2+(p-1)(q/p)^2$.

Put $\theta=\theta_p$. When $2\le a<p-1$, \eqref{eq:35} gives
$S/r^2\le(a+x^2)/(2(a+x)^2)\le1/4$ because this function decreases for $0\le x\le1$.
For $a=p-1$,
\[
\frac{S}{r^2}\le\frac12-\frac{(p-1)(p-2)}{2(p-1+x)^2}\le\frac12-\theta.
\]
For $a=1$ the first construction gives $S/r^2\le1/2-x/(1+x)^2$. Alternatively, use the
construction in \eqref{eq:36} for $q$ rows and append columns $q,\ldots,q+s-1$. The
upper right block vanishes and the new diagonal block is lower triangular with diagonal
one. This adds $qs+s(s-1)/2$ to the index sum. Taking the better of the two bounds gives
\begin{equation}\label{eq:37}
\frac{S}{r^2}\le\frac12-\frac{\max(x,\theta)}{(1+x)^2}\le\frac12-\frac{\theta}{(1+\theta)^2}.
\end{equation}
Here $x/(1+x)^2$ increases on $[0,1]$. Since $0<\theta<1/2$, the upper bound in
\eqref{eq:37} also covers the other cases. By Theorem~\ref{res:6.2}
we obtain $\beta_p\le 1/2-\theta_p/(1+\theta_p)^2$. The sharper
bound \eqref{eq:8} will follow from the estimates in
Section~\ref{sec:global}.

\section{The nilpotency index and the maximum of the profile}\label{sec:8}

Let $\nu_p(N)=\min\{k\ge1:A^k=0\text{ over }\mathbb F_p\}$. The continuous function in
\eqref{eq:7} also determines the limiting fluctuations of this index.

\begin{corollary}[Subsequential limits]\label{res:8.1}
The subsequential limits of $f_p(r)$ form the entire interval $[1/(2(p-1)),\beta_p]$.
The subsequential limits of $\nu_p(N)\sqrt{\log\log N/\log N}$ form the interval
\begin{equation}\label{eq:38}
\left[\sqrt{2/\beta_p},\,2\sqrt{p-1}\right].
\end{equation}
For every odd prime $p$ the lower endpoint in \eqref{eq:38} is
$\sqrt{2/\Phi_p(0)}$ and is attained in the limit along $N=m_p(p^t)$.
\end{corollary}
\begin{proof}
By \eqref{eq:7} and \eqref{eq:28} the set of subsequential limits of $f_p$ is exactly
the image of $\Phi_p$ on $[0,1]$. Continuity and the minimum proved
in Section~\ref{sec:7.1} give the first interval.

The thresholds increase strictly. A nonzero column of $A^{r+1}=A^rA$ requires a nonzero
column of $A^r$ at a smaller index, since $A$ is strictly upper triangular. Thus
$\nu_p(N)=r+1$ for $m_p(r)\le N<m_p(r+1)$. Write $h(N)=\sqrt{\log\log N/\log N}$. As
$f_p(r)$ stays bounded above and away from zero for large $r$, we have $\log\log
m_p(r)\sim2\log r$, and hence
\[
(r+1)h(m_p(r))=\sqrt{2/f_p(r)}+o(1).
\]
By periodicity and uniform continuity in \eqref{eq:7}, $f_p(r+1)-f_p(r)\to0$. The same
asymptotic therefore holds with $h(m_p(r+1))$ on the left. Since $h$ is eventually
decreasing, the estimate holds uniformly on the intervening interval.

Taking all subsequential limits now amounts to applying $y\mapsto\sqrt{2/y}$ to the
first interval. This gives \eqref{eq:38}, including both endpoints.
The specialization follows by taking $r=p^t$ in the displayed
asymptotic and using Theorem~\ref{th:main}, proved below.
\end{proof}

\subsection{The maximum at phase zero}\label{sec:8.1}

For the rest of the paper let $p$ be odd. Write $R(y)=\Phi_p(\log_p y)$
for $y>0$, $\alpha=R(1)$ and $\beta=\beta_p$. Then $R(py)=R(y)$.
By \eqref{eq:20} and \eqref{eq:28}, rescaling $y$ by a power of $p$
when necessary, we have
\begin{equation}\label{eq:limit}
 y^2 R(y)=\lim_{k\to\infty}p^{-2k}J(\lfloor yp^k\rfloor).
\end{equation}
To prove \eqref{eq:peak} it suffices to show that $R(y)<\alpha$
on $[Q/p,Q]\setminus\{1\}$, where $Q=p-1$.

Let $z=n+x$ with $n\ge1$ integral and $0\le x\le1$. Take $q=p^k$
and $s=\lfloor qx\rfloor$ in \eqref{eq:21}. Dividing by $q^2$ and
passing to the limit gives
\begin{equation}\label{eq:cell}
 z^2R(z)\le (1-x)J(n)+xJ(n+1)+(n+x^2)/2,
\end{equation}
where the case $x=1$ follows by continuity. At an integer the lower
bound in \eqref{eq:21} also gives
\begin{equation}\label{eq:int}
 J(n)+n\alpha\le n^2R(n)\le J(n)+n/2.
\end{equation}
In particular $J(N)\le\alpha N(N-1)$ at every power $N$ of $p$.

Equations \eqref{eq:limit} and \eqref{eq:int} also give
\begin{equation}\label{eq:criterion}
 \alpha=\sup_{k\ge1}\frac{J(p^k)}{p^k(p^k-1)},\qquad
 \beta=\sup_{n\ge1}\frac{J(n)+n\alpha}{n^2}.
\end{equation}
For the second equality, take $n=\lfloor yp^k\rfloor$ for any
maximizer $y$. The terms of the supremum then tend to $R(y)$.
Thus $\beta=\alpha$ is equivalent to $J(n)\le\alpha n(n-1)$ for
all $n\ge1$.

By \eqref{eq:31}, $J(p)\ge p-1$. Taking $p-1$ zeros and one index
$p-1$ gives equality. Equation~\eqref{eq:int} now yields
\begin{equation}\label{eq:alpha}
 \frac1p\le\alpha\le\frac{3p-2}{2p^2}<\frac12.
\end{equation}

\subsection{Two identities at prime powers}
Fix an odd prime $p$ and $N=p^t$ with $t\ge1$. Work in the truncated
polynomial algebra
\[
 \calA_N=\F_p[X_0,\ldots,X_{N-1}]/(X_0^p,\ldots,X_{N-1}^p),
 \qquad Y_i=\sum_{j=0}^{N-1}\binom ij X_j\quad(0\le i<N).
\]
Let $\ord$ be least monomial weight for $\mathrm{wt}(X_j)=j$, with
$\ord(0)=+\infty$. In a product of row forms, a monomial with
multiplicities $a_j<p$ has coefficient equal to the corresponding
permanent divided by $\prod_j a_j!$. Multiplicity at least $p$ makes
the permanent zero. Thus $J(n)=\ord(\prod_{i<n}Y_i)$ for $n\le N$.

Write $P=\prod_{i<N}Y_i$. Translation $\tau:Y_i\mapsto Y_{i+1\bmod N}$
sends $X_j$ to $X_j+X_{j+1}$ with $X_N=0$. This follows by identifying
the basis $X_j$ of the space of linear forms with $(g-1)^j$ in
$\F_p[g]/(g^N-1)$, so that $Y_i$ corresponds to $g^i$.
The translation preserves least weight and $\tau-1$ raises it by at
least one. Every affine permutation $i\mapsto ai+b$ modulo $N$ with
$p\nmid a$ preserves least weight. On linear forms it acts by
$f(g)\mapsto g^b f(g^a)$, sending $X_j$ to $a^jX_j$ plus terms
of higher weight. These changes extend to $\calA_N$ because
the $p$th power of every linear form is zero.

\begin{lemma}\label{lem:near}
For every odd prime $p$ and $N=p^t$ with $t\ge1$,
\begin{equation}\label{eq:near}
 J(N-1)=J(N)-(N-1),\qquad J(N+1)=J(N).
\end{equation}
\end{lemma}
\begin{proof}
Let $V=\prod_{1\le i<N}Y_i$, so $P=X_0V$ and $\ord(V)=J(N-1)$
by translation. Differentiation descends to the truncated algebra.
All monomials of $P$ contain $X_0$ with exponent between $1$ and $p-1$.
Hence $\ord(\partial_{X_0}P)=J(N)$. In characteristic $p$ we have
$\sum_{i=0}^{N-1}T^i=(T-1)^{N-1}$, so
\[
 \partial_{X_0}P=\sum_{i=0}^{N-1}\tau^i V=(\tau-1)^{N-1}V.
\]
This gives $J(N)\ge J(N-1)+N-1$. Appending column $N-1$ to a
minimizing list for $N-1$ proves the opposite inequality.

Since $\tau P=P$, the same identity gives
\[
 (\tau-1)^{N-1}(X_0P)=P\sum_{i=0}^{N-1}Y_i=X_{N-1}P.
\]
Only $Y_{N-1}$ contains $X_{N-1}$, so multiplication on the right
kills no monomial of $P$ for odd $p$. It follows that
$\ord(X_0P)=J(N)$. In the larger algebra $\calA_{pN}$ the next row
form is $X_0+X_N$. The terms containing $X_N$ have strictly larger
weight. This proves the second identity.
\end{proof}

\subsection{A reflection identity for every odd prime}
We shall use the following identity both to reduce row indices
modulo a power of $p$ and to determine the first range of $J$.

\begin{proposition}\label{prop:reflection}
Let $p$ be odd, $N=p^t$, $c=(p-1)/2$ and $0\le n\le 2cN$. Then
\begin{equation}\label{eq:reflection}
 J(2cN-n)=J(n)+(cN-n)(N-1).
\end{equation}
For $0<y<2c$ it follows that
\begin{equation}\label{eq:reflectR}
 R(2c-y)-\frac1{4c}
 =\left(\frac{y}{2c-y}\right)^2\left(R(y)-\frac1{4c}\right).
\end{equation}
Every maximizing phase has a representative $y$ in $[2c/p,c]$.
\end{proposition}

\begin{proof}
First reduce the first $n$ row indices modulo $N$. Denote the
resulting multiplicities by $a_i$ and write $Y^a=\prod_{i<N}Y_i^{a_i}$
in $\calA_N$. All $a_i\le p-1$, so this product is nonzero.
We claim that $J(n)=\ord(Y^a)$. In $\calA_{pN}$ each original row
form is its reduced form plus a linear combination of $X_j$ with
$j\ge N$, by the binomial theorem modulo $p$. Removing any $k$
factors from $Y^a$ gives, up to a nonzero scalar, a mixed derivative
of order $k$ in the $Y_i$. Each such differentiation lowers weight
by at most $N-1$, since it is a linear combination of the
$\partial_{X_j}$ for $j<N$. Thus a term with $k>0$ high factors
in the expansion has weight at least $\ord(Y^a)+k$.
This proves the claim, including the case $n=0$.

For a multiplicity vector $b$ of degree $n$ with $0\le b_i<p$,
write $\bar b_i=p-1-b_i$ and $b^*_i=\bar b_{N-1-i}$, and use
the same notation for $a$. The homogeneous component of degree
$(p-1)N$ is one-dimensional, generated by the product of the
$(p-1)$st powers of the variables in either basis. Testing whether
$Y^a X^{\bar b}$ is nonzero in these two bases gives
\[
 [X^b]Y^a\ne0
 \quad\Longleftrightarrow\quad [Y^{\bar a}]X^{\bar b}\ne0.
\]
For the Pascal matrix $\mathcal P_N$ of order $N$ we have, for $i\le j$,
\[
 (\mathcal P_N^{-1})_{ji}=(-1)^{j-i}\binom ji
 =\binom{N-1-i}{N-1-j}\pmod p .
\]
The first equality follows by binomial inversion. For the second,
compare degree $j-i$ in $(1+z)^{N-1-i}=(1+z^N)(1+z)^{-1-i}$
over $\F_p$. Transposing the permanent for the coefficient in the
$Y$ basis and reversing both index orders now gives the equivalent
condition $[X^{b^*}]Y^{a^*}\ne0$. The factorials in this conversion
are units. The vector $a^*$ counts the first $2cN-n$ indices reduced
modulo $N$, since the omitted indices $n,\ldots,2cN-1$ are reversed.
Also $\mathrm{wt}(X^{b^*})=\mathrm{wt}(X^b)+(cN-n)(N-1)$.
Minimizing proves~\eqref{eq:reflection}.

Take $n=\lfloor yN\rfloor$ and divide by $N^2$. For a minimizing
permanent of order $m+1$, expansion in the last row gives a nonzero
cofactor. Its indices are below $m$, so $J(m)\le J(m+1)$.
Appending column $m$ to a minimizing list gives $J(m+1)\le J(m)+m$.
Thus replacing a floor by a ceiling costs at most $2cN$ here.
Equation~\eqref{eq:limit} gives
$(2c-y)^2 R(2c-y)=y^2R(y)+c-y$, proving~\eqref{eq:reflectR}.
Use the period $[2c/p,2c)$. If $c<z<2c$ had $R(z)=\beta$, then
$\beta\ge\alpha\ge1/p>1/(4c)$ would imply $R(2c-z)>\beta$,
a contradiction.
\end{proof}

\subsection{A norm identity and an exact initial range}\label{sec:norm}

We pair the folded row product with complementary monomials in
$\calA_p$. The case of $p-1$ copies of a basis is related to
Alon, Linial and Meshulam~\cite[Lemma 3.5]{ALM}. For an $n\times n$
matrix $C$ and the $k\times k$ all-ones matrix $\mathbf J_k$, put
\[
 P_k(C)=\frac{\operatorname{per}(C\otimes\mathbf J_k)}{(k!)^n}
 \qquad(1\le k<p).
\]
This is the coefficient of $(X_1\cdots X_n)^k$ in the product of the
$k$th powers of the row forms. In characteristic $p$,
$P_{p-1}(C)=\det(C)^{p-1}$, as in DeVos~\cite[Lemmas 2.6 and 2.12]{DeVos}.
This gives the saturated case $k=p-1$ of \eqref{eq:norm} for the
Vandermonde matrix over $\F_p$. For the minimum below we also need
the intermediate powers, with only $k+1$ variables.

\begin{theorem}\label{th:norm}
For $0\le k\le p-1$ put
\[
 c_k=(-1)^{\binom{k+1}{2}}\prod_{l=0}^k\binom kl .
\]
In $\F_p[X_0,\ldots,X_k]/(X_0^p,\ldots,X_k^p)$ one has
\begin{equation}\label{eq:norm}
 \left(\prod_{u\in\F_p}\sum_{i=0}^k u^iX_i\right)^k
 =c_k X_0^k\prod_{i=1}^k X_i^{p-1}.
\end{equation}
Here $u^0=1$, also for $u=0$. The same identity holds with
$\binom ui$ in place of $u^i$. For $0\le n\le p(p-1)$,
writing $n=kp+s$ with $0\le s<p$, we have
\begin{equation}\label{eq:exactrange}
 J(n)=(p-1)\left(\binom{k+1}{2}+\max(0,s+k+1-p)\right).
\end{equation}
\end{theorem}

\begin{proof}
Work first with all $p$ variables in $\calA_p$. Put
$L_u=\sum_{i=0}^{p-1}u^i X_i$, $W=\prod_{u\in\F_p} L_u$,
$h=p-1-k$ and $r=ph$. Write $[{\rm top}]$ for extraction of the
coefficient of $\prod_{i=0}^{p-1}X_i^{p-1}$. Introduce $r$ independent
indeterminates $z_1,\ldots,z_r$ and let
\[
 D(\mathbf z)=[{\rm top}]\,W^k\prod_{\ell=1}^r L_{z_\ell},
 \qquad E(T)=(1-T^{p-1})^k\prod_{\ell=1}^r(1-z_\ell T).
\]
We claim the polynomial identity
\begin{equation}\label{eq:detpair}
 D(\mathbf z)=\det\left([T^{pj-i}]E(T)\right)_{1\le i,j\le p-1}.
\end{equation}
Both sides have degree at most $p-1$ in each variable, so it suffices to
evaluate on $\F_p^r$. At such a point let $m_a$ count the occurrences
of $a$ among the $r$ entries, plus $k$. Then
$E(T)=\prod_a(1-aT)^{m_a}$. If all $m_a=p-1$, the left side is one.
Indeed the $L_a$ are a basis by the Vandermonde determinant, and
the product of the $(p-1)$st powers is fixed under elementary shears,
permutations and nonzero rescalings in the truncated algebra.
The right side is also one, since $E=(1-T^{p-1})^{p-1}$ gives the
identity matrix.

Otherwise some $m_a\ge p$, and the left side vanishes. Write
$E=(1-aT^p)H$ by removing $p$ of the $p(p-1)$ linear factors, so
$\deg H\le p(p-2)$ even if $a=0$. With
$B_j=([T^{pj-i}]H)_{i=1}^{p-1}$ and coefficients of negative powers of $T$
interpreted as zero, the columns are $B_j-aB_{j-1}$. Since $B_0=B_{p-1}=0$,
the determinant vanishes. This proves \eqref{eq:detpair}.

Let $e_b$ denote the elementary symmetric polynomial of degree $b$
in the $z_\ell$, zero outside $0\le b\le r$. A term in column $j$
using $T^{(p-1)l}$ from the first factor of $E$ has degree
$pj-i-(p-1)l$ in the $z_\ell$. Since this cannot exceed $ph$,
we must have $l\ge l_j=\max(0,j-h)$. Indeed $l\le j-h-1$
would leave degree at least $ph+j-h>ph$ when $j>h$. Thus
\begin{equation}\label{eq:topbound}
 \deg D\le (p-1)\binom p2-(p-1)\binom{k+1}2 .
\end{equation}
The part of this degree is
\[
 c_k\det(e_{a_j-i})_{1\le i,j\le p-1},
 \qquad a_j=pj-(p-1)l_j .
\]
Indeed the positive $l_j$ run from $1$ through $k$, and the sum of
the elementary symmetric degrees is even.

For the diagonal term put $d_j=a_j-j=(p-1)\min(j,h)$.
Choose the first $d_j$ variables in each $e_{d_j}$. The resulting
monomial $z^\lambda$ has $\lambda_i=\#\{j:d_j\ge i\}$ for
$1\le i\le r$. Its coefficient in the diagonal product is one.
For each $m$ the total degree in the first $m$ variables reaches
$\sum_j\min(m,d_j)$, forcing every factor to attain its own maximum.
Taking $m=d_j$ forces the choice of the first $d_j$ variables in
that factor. No other permutation
can contribute it. Indeed, for a nonidentity permutation let $j$ be its first
moved column. Its factor size is $a_j-\sigma(j)<d_j$. Earlier
sizes are unchanged, and each later factor can use at most $d_j$
of the first $d_j$ variables. The diagonal choices already attain
that maximum in every later column, since the $d_j$ are nondecreasing.
Thus the perturbed product cannot attain the required degree in the
first $d_j$ variables. A negative factor size gives zero immediately.
This proves $[z^\lambda]D=c_k\ne0$.

For any list $v_1,\ldots,v_r$ with $0\le v_i<p$, the coefficient
of $\prod z_i^{v_i}$ in $D$ pairs $W^k$ with $\prod X_{v_i}$.
Every monomial of $W^k$ has a unique complementary exponent vector
up to ordering the list. Consequently \eqref{eq:topbound} gives
$\ord(W^k)\ge(p-1)\binom{k+1}2$. The list $\lambda$ consists of
$p-1$ copies of each index from $k+1$ to $p-1$, and $h$ zeros.
Its complement is precisely the exponent vector on the right of
\eqref{eq:norm}. After setting $X_{k+1},\ldots,X_{p-1}$ to zero
this is the only monomial of degree $kp$ that can attain that weight
or higher, by filling the largest indices first. This proves
\eqref{eq:norm}, including the case of an empty auxiliary list.

Changing from the power basis to the binomial basis sends each $X_i$
to a linear combination of $X_j$ with $j\ge i$ and diagonal entry
$1/i!$. It fixes $X_0$, preserves least weight and fixes the displayed
monomial in the smaller algebra, since every nonzero diagonal entry
has $(p-1)$st power one. This proves the binomial version.

By the folding argument in Proposition~\ref{prop:reflection} with
$N=p$, $J(kp)=(p-1)\binom{k+1}2$. For $0\le s\le h$, the additional
$s$ rows simply supply $X_0^s$ in the smaller algebra, since all
positive indices there are saturated. Monotonicity gives equality
throughout this range. For $s>h$, put $n'=(p-2-k)p+(p-s)$.
Here $n'=p(p-1)-n$ and $p-s\le k$, so the previous case applies
to $n'$. Substituting in \eqref{eq:reflection} gives
\eqref{eq:exactrange}.
\end{proof}

\paragraph{When the elementary lower bound is exact.}
We give a finite criterion for $m_p(r)=L_p(r)$.
Write $Q=p-1$ and $S(r)=\sum_{i=0}^{r-1}\lfloor i/Q\rfloor$.
In increasing order, any feasible square list dominates
$(\lfloor i/Q\rfloor)_{0\le i<r}$ entry by entry. Thus equality
in the prime product holds exactly when $J(r)=S(r)$.
For $0\le r\le Q$ equality holds. For $r>Q$ take the unique power
$q=p^t$, $t\ge0$, such that $Qq\le r<pQq$.
If $r<Q^2q$, equality holds precisely when $Qq\mid r$.
If $r\ge Q^2q$, equality holds precisely when it holds at $pQq-r$.
This second rule strictly decreases the argument.

To prove the first rule let $z=r/q$ and let $F$ interpolate the values
of $J$ in \eqref{eq:exactrange} linearly between consecutive integers.
For the least possible list the quotient indices are
$h_i=\lfloor\lfloor i/Q\rfloor/q\rfloor=\lfloor i/(Qq)\rfloor$.
Hence $q^{-1}\sum_i h_i$ is the linear interpolant $L(z)$ through
$L(aQ)=Q\binom a2$. If this list has nonzero permanent, the first
inequality of \eqref{eq:23} gives $L(z)\ge F(z)$. Yet for $1\le a<Q$,
\[
 F(z)-L(z)=
 \begin{cases}
 (Q-a)(z-aQ),&aQ\le z\le ap,\\
 a((a+1)Q-z),&ap\le z\le(a+1)Q.
 \end{cases}
\]
This is positive in the interior of each interval $[aQ,(a+1)Q]$.
For $1\le a\le Q$, \eqref{eq:exactrange} gives
$J(aQ)=Q\binom a2=S(aQ)$. Lifting the optimal list in each residue
class as in Lemma~\ref{res:6.1} gives $Q$ copies of every index
from $0$ to $aq-1$. This proves equality at $r=aQq$ and establishes
\eqref{eq:6} in full. Finally \eqref{eq:reflection} with $N=pq$
also holds with $S$ in place of $J$, since
$\lfloor i/Q\rfloor+\lfloor(QN-1-i)/Q\rfloor=N-1$.
Thus $J-S$ is invariant under $r\mapsto pQq-r$, proving the second rule.

\subsection{Bounds at phase zero}\label{sec:coarse}

\begin{proposition}\label{prop:coarse}
For every odd prime $p$,
\begin{equation}\label{eq:lambdap}
 \lambda_p:=\frac{23p^2-38p+22}{20p^2(p-1)}
 \le\alpha\le\frac{5p^3-3p^2+7p-7}{4p^4}<\frac5{4p}.
\end{equation}
\end{proposition}
\begin{proof}
At $N=p^t$, $t\ge1$, let $x_b$ be the proportion of indices with leading
base-$p$ digit $b$ in a minimizing list of length $N$. Put $u=\sum_b bx_b$.
Then $u\ge u_0=(p-1)/p$ by \eqref{eq:31}. For each digit $b$,
the remaining parts of the $Nx_b$ indices are minimized by filling
the smallest values first, each at most $p-1$ times. This gives
\[
 \frac{J(N)}{N^2}\ge \frac up+\frac{\sum_b x_b^2}{2(p-1)}-\frac1{2N}.
\]
Indeed $\sum_{i<l}\lfloor i/(p-1)\rfloor\ge l^2/(2(p-1))-l/2$.
Set $A=(4p+3)/(10p)$, $B=(p+2)/(10p)$ and
$w_b=\max(A-Bb,0)$. Only $b\le3$ can contribute, and
$A-3B=(p-3)/(10p)$ vanishes when $p=3$. Direct summation gives
$\sum w_b=1$, $\sum b w_b=u_0$,
$\sum w_b^2=A-Bu_0$. Expanding $\sum(x_b-w_b)^2\ge0$ gives
$\sum x_b^2\ge 2(A-Bu)-(A-Bu_0)$. Since $1/p-B/(p-1)>0$,
substitution followed by $u\ge u_0$ and passage to the limit gives
$\alpha\ge\lambda_p$.

For the upper bound set $q=p^2$, $H=(p+1)/2$ and $b=(p-3)/2$,
so $H+b=Q$. In $\calA_q$ keep only the three disjoint blocks of
variables occurring in
\[
 A_x=\sum_{v=0}^H\binom xv X_v,\qquad
 B_x=\sum_{v=0}^b\binom xv X_{p+v},\qquad
 C_x=X_{pH}+xX_{pH+1}\quad(0\le x<p).
\]
By \eqref{eq:22}, the row $pi+x$ becomes
$A_x+iB_x+\binom iH C_x$. Give the three blocks auxiliary weights
$0,1,H$, respectively. For each $x$ the product over $0\le i<p$
has no nonzero term of auxiliary weight below $Q$.
Indeed this product is obtained from the binomial form of $W$ in
Theorem~\ref{th:norm} by substituting $A_x,B_x,C_x$ for the
variables of indices $0,1,H$ and setting the others to zero.
The substitution respects the truncation and the auxiliary weights,
and the proof of that theorem gives $\ord(W)=Q$.

In the product over all $x$ take the component of auxiliary weight
$pQ$ and total degree $p$ in the third block. Each group must have
weight $Q$. Since $2H>Q$, at most one factor $C_x$ can occur in a
group, so each group supplies exactly one. Its contribution
is a nonzero multiple of $A_x^H B_x^b C_x$. Its scalar is
\[
 \sum_{i\in\F_p}\binom iH(-i)^b\ne0,
\]
since the polynomial has degree $p-1$ with nonzero leading coefficient.
Here $(-i)^b$ is the coefficient of $A^{p-1-b}B^b$ in
$\prod_{j\ne i}(A+jB)$, by division of $A^p-AB^{p-1}$ by $A+iB$.
This coefficient formula holds for $0\le b<p-1$.

The selected component is therefore a nonzero scalar times
\[
 \left(\prod_x A_x\right)^H
 \left(\prod_x B_x\right)^b
 \prod_x C_x .
\]
Apply \eqref{eq:norm} with exponents $H,b,1$ in the three blocks.
Their variables are disjoint, so the product is a nonzero monomial.
No other component can cancel it, as both auxiliary weight and
third-block degree are determined by the monomial. The offsets of
the last two blocks contribute $p\cdot pb+pH\cdot p=qQ$
to its ordinary weight. Hence
\begin{equation}\label{eq:square}
 J(q)\le Q\left(q+\binom{H+1}2+\binom{b+1}2+1\right)
       =\frac{Q(5q+7)}4 .
\end{equation}
The upper bound follows from $q^2\alpha\le J(q)+q/2$ in
\eqref{eq:int}.
\end{proof}

\subsection{Exclusion using the exact initial range}\label{sec:middle}

\begin{proposition}\label{prop:middle}
For $2Q/p\le y\le Q$ we have $R(y)<1/p\le\alpha$.
\end{proposition}
\begin{proof}
Set $z=py$ and let $F$ interpolate $J$ linearly between consecutive
integers on $[2Q,pQ]$. By \eqref{eq:exactrange}, for $2\le k\le Q$
the function $F$ rises with slope $Q$ on $[kQ,kp]$ to $Q\binom{k+1}2$.
It is constant at this value on $[kp,(k+1)Q]$ when $k<Q$.
Equation~\eqref{eq:cell} and $x^2\le x$ give
$z^2R(z)\le F(z)+z/2$. Write $D(z)=z^2/p-F(z)-z/2$.
On each constant piece of $F$, $D$ increases. On a rising piece put
$u=kp-z\in[0,k]$. Then
\[
 D(z)=\frac{k}{2}\big((k-2)p+k+1\big)
       +(p-\tfrac12-2k)u+\frac{u^2}{p}
 \ge \frac{k(k-2)(p-1)}2+\frac{u^2}{p}.
\]
Indeed $p\ge k+1$ implies $p-\tfrac12-2k\ge\tfrac12-k$, and
$(\tfrac12-k)u\ge(\tfrac12-k)k$. If $k=2$ and $u=0$, the exact expression gives $3$.
Thus $D(z)>0$ throughout, proving the assertion by periodicity.
\end{proof}

\subsection{Approaching a prime power from below}\label{sec:left}

\begin{lemma}\label{lem:two}
For $N=p^t$, $t\ge2$, and $M=N/p$, we have
\begin{equation}\label{eq:two}
 J(N-2)\le J(N-1)-(p-1)(M-1).
\end{equation}
\end{lemma}
\begin{proof}
Let $V=\prod_{1\le i<N}Y_i$. Translation gives $\ord(V)=J(N-1)$.
In a least-weight monomial of $V$ some index $j$
is prime to $p$, since the $M$ multiples of $p$ can hold at most
$QM=N-M<N-1$ factors. Hence
\begin{equation}\label{eq:der}
 \ord(\partial_{X_j}V)=J(N-1)-j .
\end{equation}
Indeed distinct surviving monomials stay distinct under differentiation.

Let $S$ be induced by $g\mapsto g^{1+p}$. In the variable $z=g-1$
the substitution is $z\mapsto z+z^p+z^{p+1}$, so $S-1$ raises weight
by at least $Q$. For $1\le u<p$ let $V_u$ omit both rows $0,u$ from $P$.
The affine permutation $i\mapsto u(i+2)\bmod N$ sends the last
two indices to $0,u$. Thus
$\ord(V_u)=J(N-2)$. As $k$ runs from $0$ to $M-1$, $(1+p)^ku\bmod N$
runs through all indices congruent to $u\bmod p$. Indeed
$v_p((1+p)^{p^a}-1)=a+1$ by induction using the binomial expansion
of the $p$th power, since $p$ is odd.

Give a tensor product of two copies of $\calA_N$ the sum of the weights.
Then $S\otimes S-1$ raises weight by at least $Q$. The expression
\[
 \sum_{u=1}^{p-1}\sum_{k=0}^{M-1}
 (S\otimes S)^k(Y_u\otimes V_u)
  =\sum_{u=1}^{p-1}(S\otimes S-1)^{M-1}(Y_u\otimes V_u)
\]
has order at least $J(N-2)+Q(M-1)$. Here we used the polynomial
identity $\sum_{k=0}^{M-1}T^k=(T-1)^{M-1}$ over $\F_p$.
The coefficient of $X_j$ in the first tensor factor is
\[
 \sum_{\substack{1\le i<N\\p\nmid i}}\binom ij
 \prod_{\substack{1\le r<N\\r\ne i}}Y_r
 =\partial_{X_j}V,
\]
since $\binom ij=0$ in $\F_p$ for $p\mid i$ and $p\nmid j$.
Extraction loses at most $j$ in weight. Comparing with \eqref{eq:der}
proves \eqref{eq:two}.
\end{proof}

\begin{proposition}\label{prop:left}
For $Q/p\le y<1$ we have
\begin{equation}\label{eq:left}
 \alpha-R(y)\ge \frac{d_p(1-y)}{py^2},\qquad
 d_p=\min\left\{\frac59\left(\frac12-\alpha\right),
                  \frac{2(p-1)}{p^2}\right\}>0 .
\end{equation}
\end{proposition}
\begin{proof}
Set $\Delta(n)=\alpha n^2-J(n)-n/2$. Equation~\eqref{eq:cell} yields
\begin{equation}\label{eq:margin}
 (n+x)^2(\alpha-R(n+x))\ge
 (1-x)\Delta(n)+x\Delta(n+1)+(\tfrac12-\alpha)x(1-x).
\end{equation}
Put $N=p^t$, $t\ge2$, and $M=N/p$. We prove $\Delta(N-j)\ge d_pN$ for $1\le j\le p$.
At $j=1$, \eqref{eq:near} and $J(N)\le\alpha N(N-1)$ give
$\Delta(N-1)\ge(1/2-\alpha)(N-1)\ge d_pN$, since $N\ge9$.
For $2\le j\le(p-1)/2$, monotonicity and \eqref{eq:two} give
\[
 \Delta(N-j)\ge
 \big(\tfrac32-\tfrac1p-(2j-1)\alpha\big)N-p+j/2+\alpha j^2.
\]
The coefficient of $N$ is at least $(3p-2)/p^2$ by \eqref{eq:alpha}.
Since $p\le N/p$, the right side is at least $2(p-1)N/p^2$.
This range is empty for $p=3$.
For $(p+1)/2\le j\le p$, use \eqref{eq:21} at $q=p$ and
$J(M-1)=J(M)-(M-1)$ to obtain
\[
 J(N-j)\le p^2 J(M)+(N-p)((p-1)/2-j)+\binom{p-j}{2}.
\]
Substituting $J(M)\le\alpha M(M-1)$ gives
\[
 \Delta(N-j)\ge(1/2-\alpha)\big((2j-p)N-j^2\big).
\]
The second factor increases on this range. At its left endpoint it is
$N-(p+1)^2/4\ge 5N/9$ because $N\ge p^2$ and $p\ge3$.

For $1-p/N\le y\le1-1/N$, apply \eqref{eq:margin} at $n+x=Ny$.
Both adjacent integer bounds apply, taking the final endpoint with
$x=1$. Periodicity gives $R(Ny)=R(y)$, and hence
\[
 \alpha-R(y)\ge \frac{d_p}{Ny^2}\ge\frac{d_p(1-y)}{py^2}.
\]
These intervals cover $[Q/p,1)$ as $t\ge2$ varies.
\end{proof}

\subsection{Differential operators for inserting rows}\label{sec:operators}

We next bound $J(N+j)$ at a power $N$ of $p$. For $Z\in\calA_N$
let $\ini(Z)$ be the sum of its monomials of least weight, with their
coefficients, and put $\ini(0)=0$. We use
$\ord(UV)\ge\ord(U)+\ord(V)$, allowing for vanishing in the truncated
algebra. All derivatives in linear coordinates act on this algebra,
since they annihilate the defining $p$th powers.

Now set $N=pM=p^t$, $t\ge1$, and $P=\prod_{i<N}Y_i$. For $0\le x<M$
use the power basis in the highest digit, writing
\begin{equation}\label{eq:basis}
 Y_{hM+x}=F_x(h)=\sum_{i=0}^{p-1}h^i A_{x,i},\qquad h\in\F_p .
\end{equation}
Indeed, setting $B_{x,k}=\sum_{v<M}\binom xv X_{kM+v}$ gives
$F_x(T)=\sum_{k<p}\binom Tk B_{x,k}$. Thus $A_{x,i}$ combines only
$B_{x,k}$ with $k\ge i$, with diagonal coefficient $1/i!$.
Both transformations are invertible. In particular
\begin{equation}\label{eq:cost}
 \ord(A_{x,i})\ge iM,\qquad
 \ord(\partial_{A_{x,i}}Z)\ge\ord(Z)-iM-(M-1).
\end{equation}
For the latter, the inverse expresses $X_{kM+v}$ using only $A_{x,i}$
with $i\ge k$.

Fix $x$ and suppress it in $A_i,F,\partial_i=\partial_{A_i}$.
Define
\begin{equation}\label{eq:operator}
 H_x=\sum_{\substack{i,j\ge0\\i+j<p}} A_{i+j}\partial_i\partial_j,
 \qquad L_x=H_x+2\partial_0 .
\end{equation}
\begin{lemma}\label{lem:delete}
Let $C$ involve only coordinates at residues other than $x$, and set
$T_a=PC A_0^a$. Then $L_xT_0=0$ and
$L_xT_a=a(a+1)T_{a-1}$ for $1\le a\le p-2$.
\end{lemma}
\begin{proof}
Put $P_x=\prod_{r\in\F_p}F(r)$. For distinct $r,s$ the contraction of
the two differentiated factors in this order is
\[
 \sum_{i+j<p}A_{i+j}r^is^j=\frac{rF(r)-sF(s)}{r-s}.
\]
After summing over ordered pairs, the multiplier of the product
omitting $F(s)$ is
\[
 2\sum_{r\ne s}\frac{r}{r-s}
 =2\left(p-1+s\sum_{u\in\F_p^\times}u^{-1}\right)=-2,
\]
since the nonzero reciprocals sum to zero for odd $p$. As
$\partial_0F(s)=1$, this proves $H_x P_x=-2\partial_0P_x$.
The other residues are constant under these derivatives. For $a\ge1$
the product rule gives
\[
 L_x(P_x A_0^a)=A_0^a L_xP_x+
 2a A_0^{a-1}\sum_i A_i\partial_iP_x+
 \bigl(a(a-1)+2a\bigr)A_0^{a-1}P_x.
\]
The middle term vanishes by homogeneity of degree $p$.
This proves both identities.
\end{proof}

\begin{lemma}[Replacing the high digits]\label{lem:compress}
With the notation of Lemma~\ref{lem:delete}, suppose $PC\ne0$ and
$0\le a\le p-2$. For arbitrary $h_1,\ldots,h_a\in\F_p$,
\[
 \ini\left(PC\prod_{\ell=1}^a F(h_\ell)\right)=\ini(T_a).
\]
\end{lemma}
\begin{proof}
The factors $F(h)$ form a basis at $x$ and $A_0=F(0)$. Thus $T_a\ne0$
since the exponent at $F(0)$ is $a+1<p$. By \eqref{eq:cost} the operator
$L_x$ lowers weight by at most $2(M-1)$. Its scalar in Lemma~\ref{lem:delete}
is a unit for $1\le a\le p-2$. Consequently
\begin{equation}\label{eq:individual}
 \ord(T_a)\le\ord(T_{a-1})+2(M-1).
\end{equation}
Induct on $a$ to show that $PC\prod_{\ell=1}^a A_{d_\ell}$ has order
strictly greater than $\ord(T_a)$ whenever some $d_\ell>0$.
The case $a=0$ is vacuous. If some $d_\ell\ge2$, remove that factor.
The remaining order is at least $\ord(T_{a-1})$ by induction.
Restoring the factor gains at least $2M$, enough by \eqref{eq:individual}.

For the remaining terms translate $F(h)$ to $F(h+c)$ at this $x$
alone. This fixes $P$ and $C$, and sends
$A_i$ to $\sum_{k\ge i}\binom ki c^{k-i}A_k$. By the inverse in
\eqref{eq:basis}, the change in $X_{kM+v}$ has weight at least $(k+1)M$,
strictly above $kM+v$. Translation thus preserves every initial part.
In the translated $T_a$ subtract $T_a$ and discard the terms already
proved to have higher order. Modulo terms of weight $>\ord(T_a)$ this gives
\[
 \sum_{k=1}^a\binom ak c^k PC A_0^{a-k}A_1^k=0
 \qquad(c\in\F_p).
\]
The degree is less than $p$ and the binomial coefficients are units.
Interpolating in the vector space modulo terms of weight $>\ord(T_a)$
proves the induction claim. Expanding the given product
now proves the lemma.
\end{proof}

\begin{lemma}[A weighted sum of the operators]\label{lem:weight}
For $0\le v<M$, the operator
$\mathcal L_v=\sum_{x<M}\binom xv L_x$ lowers weight by at most $M-1+v$.
\end{lemma}
\begin{proof}
The first derivatives satisfy the bound by \eqref{eq:cost}. In a second
derivative term, the sum of the two high digits removed is at most $i+j$,
and the high digit inserted is at least $i+j$. If $b,c$ are the two low
indices removed and $d$ the one inserted, the coefficient contains the sum
\[
 \sum_{x<M}\binom xv\binom xd U_{b,x}U_{c,x},\qquad
 U_{b,x}=(-1)^{b-x}\binom bx=\binom{M-1-x}{M-1-b}\quad\text{in }\F_p .
\]
Here $U$ is the inverse Pascal matrix, with zero entries for $x>b$.
Indeed, $\partial_{A_{x,i}}$ is a linear combination of
$\sum_{b<M}U_{b,x}\partial_{X_{kM+b}}$ for $k\le i$, while multiplication
by $A_{x,i+j}$ uses the direct coefficients $\binom xd$.
The last identity follows by taking degree $b-x$ in
$(1+z)^{M-1-x}=(1+z^M)(1+z)^{-1-x}$. All high-digit basis coefficients
are independent of $x$. Consequently the sum is the reduction of
\[
 \sum_{x=0}^b(-1)^{b-x}\binom bx g(x),\qquad
 g(T)=\binom Tv\binom Td\binom{M-1-T}{M-1-c}.
\]
This is the $b$th forward difference at zero. The polynomial $g$ over
$\mathbb Q$ has degree $v+d+M-1-c$ and takes integer values here.
If $b+c-d>M-1+v$ the difference vanishes before reduction.
This proves the weight bound even when the factorials in $g$ are
divisible by $p$.
\end{proof}

\subsection{The insertion inequality}\label{sec:insertion}

\begin{theorem}[Insertion inequality]\label{th:insertion}
For every $N=pM=p^t$ with $t\ge1$ and every $0\le j\le(p-2)M$,
\begin{equation}\label{eq:insert}
 J(N+j)\le J(N)+(M-1)j+J(j)
            \le J(N)+\tfrac32(M-1)j .
\end{equation}
\end{theorem}
\begin{proof}
The assertion for $j=0$ is immediate. Let $a_x$ count the integers in
$[0,j)$ congruent to $x$ modulo $M$. In particular $a_x\le p-2$.
Project the first $N+j$ row forms onto $\calA_N$. The first $N$ give $P$.
The rest have indices $0,\ldots,j-1$. By Lemma~\ref{lem:compress}, applied
one residue at a time, their product with $P$ has the same initial part as
\[
 Z=P\prod_{x<M} A_{x,0}^{a_x}.
\]
All intermediate products are nonzero because the row forms are a basis
and their exponents are at most $p-1$. Hence $J(N+j)\le\ord(Z)$.

We need a minimizing list for $J(j)$ with all indices below $M$.
The folding argument in Proposition~\ref{prop:reflection} with
modulus $M$ gives such a list, since $j\le(p-2)M$. In fact the
projection onto $\calA_M$ has row multiplicities $a_x$, all below
$p$, and has order $J(j)$. If $M=1$, the list of $j$ zeros works
directly, since $j!\ne0$ in $\F_p$.

Let $v_1,\ldots,v_j<M$ be such a minimizing list and let $C$ be
the matrix with columns $\binom{x}{v_i}$ and $a_x$ copies of row $x$.
Its permanent is nonzero. By Lemma~\ref{lem:delete},
\begin{equation}\label{eq:extract}
 \mathcal L_{v_1}\cdots\mathcal L_{v_j} Z
 =\per(C)\left(\prod_{x<M}(a_x+1)!\right) P .
\end{equation}
Indeed, the operators $L_x$ at distinct residues commute. A term in
the expansion vanishes if any $L_x$ occurs more than $a_x$ times.
Thus each must occur exactly $a_x$ times. Its local multiplier is
$a_x!(a_x+1)!$, and the sum of the assignment weights is
$\per(C)/\prod_x a_x!$, accounting for the repeated rows.
Every factorial here is a unit. Lemma~\ref{lem:weight} bounds the total
loss in \eqref{eq:extract} by $j(M-1)+\sum_i v_i$, proving the first
inequality in \eqref{eq:insert}.

For the second, choose $a_x$ copies of column index $x$ instead.
The resulting matrix is block lower triangular with all-ones diagonal
blocks, of permanent $\prod_x a_x!\ne0$. Writing $j=bM+r$, $0\le r<M$,
\[
 J(j)\le\sum_{x<M}xa_x=b\binom M2+\binom r2
     =\tfrac12\bigl(j(M-1)-r(M-r)\bigr).
\]
\end{proof}

With $j=\lfloor sN\rfloor$ and $0<s\le1-2/p$, divide
\eqref{eq:insert} by $N^2$ and use \eqref{eq:limit} as $t\to\infty$.
Here $N+j=\lfloor(1+s)N\rfloor$. We obtain
\begin{equation}\label{eq:limitinsert}
 (1+s)^2R(1+s)\le\alpha+\frac{s}{p}+s^2R(s)
                   \le\alpha+\frac{3s}{2p}.
\end{equation}
For the second inequality use the preceding bound on $J(j)$.
The estimate $\alpha\ge1/p$ in \eqref{eq:alpha} gives
\begin{equation}\label{eq:right}
 (1+s)^2\bigl(\alpha-R(1+s)\bigr)
 \ge (2\alpha-3/(2p))s+\alpha s^2\ge s/(2p).
\end{equation}
This proves $R(y)<\alpha$ on $(1,2Q/p]$.

\paragraph{Shorter route to strictness.}
For uniqueness alone, Lemma~\ref{lem:compress} and \eqref{eq:individual}
already give $\ord(Z)\le J(N)+2j(M-1)$ by removing one factor at
a time. Passing to the limit gives
$(1+s)^2 R(1+s)\le\alpha+2s/p<\alpha(1+s)^2$ for $s>0$
in the same range. This argument bypasses Lemma~\ref{lem:weight}
and the permanent extraction in \eqref{eq:extract}.

\subsection{A refinement for short increments}\label{sec:shifts}

When $1\le j\le p$ and $p\ge5$, a shift of the rows gives a
stronger bound of order $O_p(t)$ as $t$ grows. We give the argument
separately since the insertion inequality already suffices for the
global maximum.

Set $N=p^t$, $t\ge2$, and $M=N/p$. Write a row index as $pa+u$
with $0\le u<p$ and $0\le a<M$. We work in $\calA_N$ and retain
the notation $P=\prod_{i<N}Y_i$. If $c$ is a polynomial over $\F_p$,
write $c_u$ for the representative of $c(u)$ in $\{0,\ldots,p-1\}$.
Define the row permutation
\begin{equation}\label{eq:shift}
 S_c(Y_{pa+u})=Y_{p((a+c_u)\bmod M)+u}.
\end{equation}
Since the $Y_i$ form a basis, this defines an automorphism of
$\calA_N$. In particular $S_c P=P$.

\begin{lemma}[Weight of a shift]\label{lem:shift}
Suppose $\deg c\le d<p$. For $0\le l\le t-2$ and $Z\in\calA_N$,
\begin{equation}\label{eq:shiftweight}
 \ord((S_c^{p^l}-1)Z)\ge\ord(Z)+p^{l+1}-d.
\end{equation}
Consequently, for $0\le h<M$ with base-$p$ digit sum $s_p(h)$,
\begin{equation}\label{eq:digits}
 \ord((S_c-1)^hZ)\ge\ord(Z)+ph-ds_p(h).
\end{equation}
\end{lemma}
\begin{proof}
In the column of index $pb+v$, $0\le b<M$, $0\le v<p$, the change
of the binomial coefficient under the row shift by $p^l c_u$ in $a$
is, by \eqref{eq:22} and Vandermonde's identity,
\[
 \left(\binom{a+p^lc_u}{b}-\binom ab\right)\binom uv
 =\sum_{1\le k\le \min(p-1,\lfloor b/p^l\rfloor)}
 \binom a{b-kp^l}\binom{c_u}k\binom uv\quad\text{in }\F_p.
\]
Reduction modulo $M$ does not affect these coefficients since $b<M$.
The last two factors are a polynomial function of $u$ of degree
at most $kd+v$, expressible in the binomial basis up to index
$\min(p-1,kd+v)$. Thus the change is a combination of columns
of index at most $pb+v-k(p^{l+1}-d)$ for the term indexed by $k$.
Indeed, writing $Y=\mathcal P_N X$ and $S_c^{p^l}(Y)=\Pi Y$ gives
$S_c^{p^l}(X)=\mathcal P_N^{-1}\Pi\mathcal P_N X$.
Thus $(S_c^{p^l}-1)X_j$ uses only $X_i$ with
$i\ge j+p^{l+1}-d$. Expanding a monomial proves
\eqref{eq:shiftweight}. Write $h=\sum_l h_lp^l$ and use
$(S_c-1)^h=\prod_l(S_c^{p^l}-1)^{h_l}$ to obtain \eqref{eq:digits}.
\end{proof}

Let $Z_d=P\prod_{i=0}^{d-1}Y_i$ and $V_d=\ord(Z_d)$ for $1\le d\le N$.
These products are nonzero since the $Y_i$ are a basis and each occurs
at most twice. Since $N+d\le2N\le(p-1)N$, the folding argument in
Proposition~\ref{prop:reflection} gives $J(N+d)=V_d$.
Lemma~\ref{lem:near} gives $V_1=J(N)$.

\begin{proposition}\label{prop:log}
For $p\ge5$, $t\ge2$, and $1\le j\le p$ one has
\begin{equation}\label{eq:log}
 0\le J(N+j)-J(N)=V_j-J(N)
 \le (p-1)(t-1)\binom j2.
\end{equation}
\end{proposition}
\begin{proof}
The first inequality follows by row expansion. Starting with $V_1$,
suppose the upper bound holds for $j=d<p$. Choose a least-weight
monomial of $Z_d$. If it contained every $X_{ph}$, $0\le h<M$,
to exponent $p-1$, then
\[
 V_d\ge\frac{p-1}{2p}N(N-p).
\]
By \eqref{eq:int} and \eqref{eq:alpha}, this exceeds $J(N)$ by at
least $(p^2-5p+3)N^2/(2p^2)$, using $N\ge p^2$.
This is strictly greater than $(p-1)(t-1)\binom{p-1}2$, since
$N^2\ge p^4(t-1)$ and
$p^2(p^2-5p+3)>(p-1)^2(p-2)$ for $p\ge5$.
This contradicts the induction hypothesis. Choose $h$ for which
the exponent is smaller than $p-1$.

Take $c(u)=\prod_{i=0}^{d-1}(u-i)$ and write $S=S_c$. Then $S$
fixes $Z_d$, and $c_d\ne0$ in $\F_p$. In $(S-1)^hY_d$ the coefficient
of $X_{pb+v}$ is
\[
 \binom dv [z^b]\big((1+z)^{c_d}-1\big)^h .
\]
Indeed this is the binomial expansion of the $h$th difference,
using \eqref{eq:22} and $b<M$. The least term is $c_d^hX_{ph}$.
Multiplying by $Z_d$ preserves the chosen monomial times this term,
with no cancellation at that weight. Thus \eqref{eq:digits} gives
\[
 V_{d+1}+ph-ds_p(h)
 \le\ord((S-1)^h Z_{d+1})=\ord(Z_d(S-1)^hY_d)=V_d+ph.
\]
The bound $s_p(h)\le(p-1)(t-1)$ completes the induction.
\end{proof}

\subsection{The global maximum and its rate of decrease}\label{sec:global}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By Propositions~\ref{prop:left} and~\ref{prop:middle} and \eqref{eq:right},
we have $R(y)<\alpha$ on
\[
 [Q/p,1),\qquad (1,2Q/p],\qquad [2Q/p,Q].
\]
These intervals cover a full multiplicative period
apart from $1$. Thus $R(y)\le\alpha$ for every $y>0$, with equality
exactly when $y\in p^\Z$. This proves \eqref{eq:peak} and
$\beta_p=\alpha$. In particular, \eqref{eq:int} gives the strict
inequality
\begin{equation}\label{eq:strictJ}
 J(n)<\alpha n(n-1)\qquad(n\ge2,\ n\notin p^\Z).
\end{equation}
Combining Proposition~\ref{prop:coarse} with Section~\ref{sec:7.3}
now proves \eqref{eq:8}.

By \eqref{eq:7} the difference $f_p(r)-\Phi_p(\log_p r)$ tends to
zero. Continuity gives convergence to $\beta_p$ whenever the distance
of $\log_p r$ to $\Z$ tends to zero. Conversely, on each closed
subset of $\mathbb R/\Z$ avoiding zero the maximum is strictly below
$\beta_p$ by compactness. This proves the assertion about sequences
and in particular the limit along powers of $p$.

It remains to establish the rate of decrease. With the global
maximum now known, we may use $R(s)\le\alpha$ in the first inequality
of \eqref{eq:limitinsert}. This sharpens \eqref{eq:right} to
\begin{equation}\label{eq:sharpright}
 \alpha-R(1+s)\ge
 \frac{(2\alpha-1/p)s}{(1+s)^2}
 \ge\frac{s}{p(1+s)^2}
 \qquad (0<s\le 1-2/p).
\end{equation}
Together with \eqref{eq:left} this gives a lower bound proportional
to $|y-1|$ for $\alpha-R(y)$ near one.
Set $F(y)=y^2R(y)$. Since $0\le J(n+1)-J(n)\le n$,
summing consecutive differences and using \eqref{eq:limit} gives
$0\le F(z)-F(y)\le(z^2-y^2)/2$ for $0<y<z$. Thus $R$ is
Lipschitz on compact subintervals of $(0,\infty)$.
For $y=p^x$ near one, the mean value theorem shows that
$|y-1|$ is bounded above and below by positive multiples of $|x|$.
Consequently there exist $c_p,C_p,\delta_p>0$ such that
\begin{equation}\label{eq:corner}
 c_p |x|\le \Phi_p(0)-\Phi_p(x)\le C_p |x|
 \qquad (|x|<\delta_p).
\end{equation}
For $x<0$ the difference quotient at zero is at least $c_p$,
and for $x>0$ it is at most $-c_p$, whenever $0<|x|<\delta_p$.
Thus the derivative cannot exist at zero or, by periodicity, at
any integer.
\end{proof}

\end{document}